\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=24mm,right=24mm,top=25mm,bottom=23mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,graphicx,xcolor,fancyhdr,titlesec}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{132D44}
\definecolor{sea}{HTML}{076D6B}
\definecolor{mute}{HTML}{465D71}
\definecolor{pale}{HTML}{ECF5F4}
\usepackage[unicode,colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Minimum permanents of regular matrices at vanishing density: progress on three conjectures of Minc and Ryser},pdfauthor={Mingzhe Sheng},bookmarksnumbered=false,hypertexnames=false}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height 0.6pt\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{7pt}{8pt}
\newcommand{\lead}[1]{\par\textbf{\color{sea}#1}\enspace}

\newcommand{\refentry}[2]{\par\hangindent=5.1em\hangafter=1\makebox[5.1em][l]{\bfseries\color{sea}#1}#2\par}

\usepackage{microtype}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
{\color{ink}\bfseries\fontsize{21}{25}\selectfont
Minimum permanents of regular matrices\\at vanishing density\par}
{\large\color{sea}Progress on three conjectures of Minc and Ryser\par}
\medskip
{\large\bfseries Mingzhe Sheng\par}
{\small\color{mute}20 December 2026 \enspace$\cdot$\enspace Primarily AI-generated preprint\par}
\bigskip
\lead{Abstract.} Fix $0<\epsilon<1/4$. For all sufficiently large $n$ and all integers $n^{3/4+\epsilon}\le k\le n$, we prove that every minimizer of the permanent among nonnegative integer matrices of order $n$ with all row and column sums equal to $k$ is a zero-one matrix. Let $m(n,k)$ denote the minimum after dividing the matrix by $k$. For $k<n$ we obtain $\log(m(n,k+1)/m(n,k))=-n/(2k(k+1))+o(n/k^2)$. When a symmetric design exists with $0<\lambda=k(k-1)/(n-1)<k<n$, its incidence matrix has smaller permanent than every non-design integer matrix of the same order and line sum. We also characterize near minimizers by their excess squared mass and the fourth spectral moment of the centered normalized matrix. The proof combines entropy comparison, an adaptive determinant estimate and a comparison of integer Gram defects. These results address Minc's conjectures 24, 6 and 5 in the stated range.

\lead{Guide to the proof.} Part I states the main results and proves the extremal assertions using Parts II and III. Part IV supplies the design comparison. Part V treats near minimizers separately. Section and equation numbers restart in each part.

{\small\color{mute}\textbf{Provenance.} The submitting contributor directed the research project and requested successive rounds of review and revision. OpenAI Codex agents developed the mathematical arguments, wrote the manuscript and performed internal reviews. Python scripts check finite identities and examples. They do not certify the asymptotic arguments. No formal verification or external peer review is claimed.\par}
\bigskip
{\large\bfseries\color{ink}Contents\par}
\setcounter{tocdepth}{0}
\makeatletter\begingroup
\renewcommand*\l@part[2]{\par\addvspace{4pt}\noindent\bfseries #1\hfill #2\par}
\@starttoc{toc}\endgroup\makeatother
\medskip
{\small\color{mute}Supplementary material. Four Python scripts in \texttt{anc/} check finite instances and identities. Their scope is described at the end of the paper.\par}
\setcounter{tocdepth}{2}
\newcommand{\division}[3]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1. #2}\setcounter{section}{0}\setcounter{equation}{0}\fancyhead[L]{\footnotesize\sffamily\color{mute}#3}\noindent{\sffamily\small\bfseries\color{sea}#1\par}\smallskip{\Large\bfseries\color{ink}#2\par}\medskip}
\division{Part I}{Extremal results for regular matrices}{I \enspace / \enspace EXTREMAL RESULTS}
We use the fixed-gap case of Part II, Lemma 1 and Part III, (3) for the adaptive first adjustment. Neither invokes this theorem. Assertions 1--3 below are proved first. The binary comparison in Part IV uses only these parts. It completes assertion 4 through \S{}9. The integer near-minimum refinement in Part V is subsequent to assertions 1--3. The order threshold is asymptotic and not numerical.

\section{Statements}

Let $J=\mathbf1\mathbf1^T/n$, $P=I-J$, $d_n=n!/n^n$ and $F(B)=\operatorname{per}(B)/d_n$. Write $\mathcal B(n,k)$ for the binary square matrices of order $n$ with all line sums $k$, and $\mathcal A(n,k)$ for their nonnegative integer counterparts. Set
\[
 m(n,k)=\min_{M\in\mathcal B(n,k)}\operatorname{per}(M/k),\qquad
 b=n/k,\quad \ell_n=\log(en).
\]

\textbf{Theorem.} Fix $0<\epsilon<1/4$. Uniformly for $n^{3/4+\epsilon}\le k\le n$, the following hold.

\par\noindent\textbf{1.}\enspace For sufficiently large $n$, every minimizer on $\mathcal A(n,k)$ belongs to $\mathcal B(n,k)$.
\par\noindent\textbf{2.}\enspace As $n\to\infty$,
\[
 \log\big(m(n,k)/d_n\big)=\frac{b-1}{2}+O(b\ell_n^6/k).
 \tag{1}
\]
A sequence of binary tables $M$ has $\operatorname{per}(M/k)/m(n,k)\to1$ if and only if, for $X=M/k-J$,
\[
 \operatorname{tr}((XX^T)^2)=o(1).
 \tag{2}
\]
\par\noindent\textbf{3.}\enspace For $k<n$,
\[
 \log\frac{m(n,k+1)}{m(n,k)}
 =-\frac{n}{2k(k+1)}+o(n/k^2).
 \tag{3}
\]
The same signed first difference holds along \textbf{every} addition of a disjoint perfect matching to a binary table satisfying $\|X\|_{\rm op}=o(1)$, with no minimization needed.
\par\noindent\textbf{4.}\enspace Whenever a symmetric design with parameters $(n,k,\lambda)$ exists, where $\lambda=k(k-1)/(n-1)$ and $0<\lambda<k<n$, every such design has smaller permanent than every binary nondesign of these parameters for sufficiently large $n$. Moreover every design beats every nonbinary integer table of line sum $k$ for sufficiently large $n$.

Thus the first, third and fourth parts concern \href{https://yair-lavi.com/mincs-list/conjecture-24/}{Minc 24}, \href{https://yair-lavi.com/mincs-list/conjecture-6/index.html}{Minc 6} and \href{https://yair-lavi.com/mincs-list/conjecture-5/index.html}{Ryser's question, Minc 5}. The exponent range allows $k/n\to0$. For fixed projective dimension $d\ge2$ and growing prime powers $q$, the order is $n=1+\cdots+q^d$. Complementary hyperplane designs have degree $q^d$ and qualify for every allowed $\epsilon$. For the hyperplanes themselves $k=1+\cdots+q^{d-1}\asymp n^{1-1/d}$. Thus each fixed $d\ge5$ qualifies for $0<\epsilon<1/4-1/d$. Projective planes themselves remain outside the range.

\textbf{Scope and prior results.} Minc 24 asks for equality of two minima, and Minc 5 asks for a design attaining the minimum. We give stronger comparisons in a restricted range. In particular we do not assert that all designs have equal permanent. \href{https://doi.org/10.1080/03081080600562670}{Wanless (2007)} obtained monotonicity in the regimes $k=o(n^{1/4})$ and $n-k=o(n^{6/7})$. See also the \href{https://yair-lavi.com/mincs-list/conjecture-6/index.html}{Minc 6 catalogue} for additional sparse progress. \href{https://hexagonmath.org/2612.02252v1}{Mani and Mittal (2026)} treat the full $k=n-1$ case of Minc 24, including equality. For binary tables with a fixed normalized singular gap \href{https://hexagonmath.org/pdf/2612.02156v1\#page=3}{Pouly, Theorem 1.2} already gives a sharper value error in a wider degree range. The point of \S{}\S{}3--7 is to establish flatness for the unknown extremizers and control integer competitors. Section 8 distinguishes the conditional matching step from its application to the minimum. On the design side, Wang and Zhu [WZ] treat the specific case $(13,9,6)$. Our results are asymptotic and do not give a numerical cutoff. For the history of the three questions see [Ry], [MM], [Mi] and [L].

\section{Upper competitor and a norm bound}

For a binary table $B=M/k$ we always have $\|B-J\|_F^2=b-1$. There exists a binary circulant with
\[
 \|M/k-J\|_{\rm op}=O(\sqrt{\ell_n/k}).
\]
Choose $k$ distinct shifts uniformly. Each nontrivial Fourier sum has expectation zero. In the martingale revealing successive shifts the change in the conditional expectation of either real or imaginary part has modulus at most two. Indeed two choices of the current shift couple the remaining samples by exchanging those shifts. The martingale tail bound and a union bound prove the assertion. The same norm estimate holds for any design by its Gram matrix. With $L$ as in Part II, Lemma 1, for either table
\[
 L(B-J)=\frac{b-1}2+O(b\ell_n/k).
\]
Since $S(B)=b/k$, the fixed-gap estimate gives the upper side of (1). The same upper bound holds for every design.

It suffices initially to study any integer table $M$ with $B=M/k$ satisfying
\[
 \log F(B)\le (b-1)/2+O(b\ell_n^6/k).
 \tag{4}
\]
We have $\|B\|_F^2=O(b+\ell_n)$. Indeed the Bethe lower bound with trial marginals $B$ gives
\[
 \log\operatorname{per} B\ge\sum_{ij}(1-B_{ij})\log(1-B_{ij})
 \ge -n+\tfrac12\|B\|_F^2,
\]
and Stirling gives the result. See for example \href{https://hexagonmath.org/pdf/2611.00118v1\#page=25}{Sra, Corollary 6.6 and (6.11)}, dropping the extra correction. Throughout Section 4 we allow $T$ a logarithmic factor above $1/k$, so the weaker bound suffices.

\section{Entropy comparison via an exact marginal adjustment}

For a doubly stochastic $C$, let $H_{\max}(C)$ be the maximum Shannon entropy over laws on permutations with marginal matrix $C$. Existence follows from Birkhoff and compactness. Put
\[
 \Phi(C)=H_{\max}(C)+\sum C_{ij}\log C_{ij}-\log d_n .
\]
Use natural logarithms and $0\log0=0$. The variational inequality for a finite sum gives
\[
 \log F(B)\ge \Phi(B)\ge\Phi(C)
 \tag{5}
\]
whenever $C$ comes from $B$ by pairwise averaging of rows or columns. The second inequality is \href{https://hexagonmath.org/pdf/2611.00118v1\#page=3}{Sra's pair-averaging theorem, Theorem 2.1}. It holds also for limits of such averages. Indeed compactness gives upper semicontinuity of $H_{\max}$, and lower semicontinuity follows since any sequence $C_j\to C$ of doubly stochastic matrices dominates $(1-o(1))C$ entrywise on the finite support of $C$. Mix a maximizing law for $C$ with any law for the residual marginals. In particular (5) holds for the additional operation $C\mapsto(1-t)C+tJ$ for $0\le t<1$. To see this, sum the infinitesimal row-pair generators $S_{ij}-I$ over all transpositions $S_{ij}$ to obtain $n(J-I)$. Repeated sweeps of all pairs with time step $-\log(1-t)/(mn)$ converge as $m\to\infty$ to left multiplication by $\exp(-\log(1-t)(J-I))=(1-t)I+tJ$.

For clarity one can recover the cited pair inequality directly. In the positive interior the entropy maximizer is a positive Gibbs law with weights $D_{ij}>0$ by Lagrange multipliers. Positivity follows by mixing with a feasible law of full support. In logarithmic weights the Hessian of the log partition function is the covariance of permutation matrices, positive definite on centered directions by the affine span of the Birkhoff polytope. Removing row and column gauges gives a differentiable local inverse and $d\Phi=\sum\log(C_{ij}/D_{ij})\,dC_{ij}$ on centered directions. For two rows $x,y$ of $D$ let $M_0$ be the symmetric matrix of permanents on deleting them and two distinct columns, with diagonal zero. Then $w^TM_0w\le(w^TM_0y)^2/(y^TM_0y)$ for real $w$. Indeed the quadratic form $z^TM_0z$ comes from applying the directional derivatives given by the other rows to $\prod z_i$, up to a constant. Real stability is preserved by nonnegative directional differentiation, so the polynomial at $w+ty$ is real-rooted. Its discriminant gives the bound.

Normalize $\operatorname{diag}(y)M_0\operatorname{diag}(y)$ to have entry sum one, write its row sums as $\pi$ and its row-normalization as $T$. Then $T$ is reversible for $\pi$, with $\langle z,Tz\rangle_\pi\le\langle z,1\rangle_\pi^2$. Scale $x$ so that $z=x/y$ has $\pi$-mean one. The two marginal rows are $\pi\odot z,\pi\odot Tz$. Along their infinitesimal averaging, the negative derivative of $\Phi$ is
\[
 \langle Tz,\log Tz\rangle_\pi-\langle z,\log Tz\rangle_\pi\ge0.
\]
The first term is nonnegative by convexity. The second is at most $\log\langle z,Tz\rangle_\pi\le0$ by Jensen. Integrate to the midpoint and use continuity and transposition. This is the two-row proof from Sra's theorem.

We next supply a reverse estimate at a smoothed $C$. A Gibbs law with nonnegative weights $D$ assigns probability proportional to $\prod_i D_{i,\sigma(i)}$. Its marginal matrix is
\[
 \mathcal M(D)_{ij}=D_{ij} W(D)_{ij},\qquad
 W(D)_{ij}=\frac{\operatorname{per}D_{\widehat i,\widehat j}}{\operatorname{per}D}.
\]
Suppose $C$ satisfies one of the two sets of hypotheses below and $\|C\|_F^2=O(b+\ell_n)$.

\par\noindent\textbullet\enspace Write $A=n^{1/4}$ and $R(X)=\operatorname{tr}((XX^T)^2)$. There is $1\le R_0=O(b+\ell_n)$ with $R(C-J)=O(R_0)$. Entries are at least $g/n$ for $g=R_0/(A\ell_n)$, and squared line norms are $O(\ell_n/k)$.
\par\noindent\textbullet\enspace $\|C-J\|_{\rm op}=o(1)$ and $\|C\|_{\max}=O(\sqrt{b/k}\,\ell_n^5)$.

Then there exists a doubly stochastic $D$ with $\mathcal M(D)=C$ and $|D-C|\le o(1)C$ entrywise. In particular
\[
 \Phi(C)=\log F(D)+\sum C_{ij}\log(C_{ij}/D_{ij})
 \ \ge\ \log F(D).
 \tag{6}
\]
The equality follows by the Gibbs variational identity, and the sum is a sum of row relative entropies on the common support.

To prove existence let $D$ vary over the compact convex set of doubly stochastic matrices satisfying $|D-C|\le\delta C$ entrywise. Take $\delta=A^{-1/4}$ in the first case and $1/4$ in the second. We always have $\|D-C\|_{\rm op}\le\delta$ by absolute line sums. In the first case $D\ge(g/2)J$ for large $n$, so $\rho_D=\|D-J\|_{\rm op}\le1-g/2$ by subtracting $(g/2)J$ and rescaling. Moreover
\[
 R(D-C)\le\|D-C\|_{\rm op}^2\|D-C\|_F^2
 \le A^{-1}\|C\|_F^2=o(1).
\]
The triangle inequality for the Schatten four-norm gives $R(D-J)=O(R_0)$. The line bounds transfer entrywise, so Part III, (3) applies uniformly with $u=g/3$. In the second case $\rho_D\le1/4+o(1)$, and the fixed-gap part of Part II, Lemma 1 applies. Let $Z=P W(D)P$ and write
\[
 W(D)=\mathbf1\mathbf1^T+Z+u\mathbf1^T+\mathbf1 v^T+c\mathbf1\mathbf1^T
\]
with $u,v$ centered. Row and column expansion gives
\[
 u+Dv+c\mathbf1=-a,\qquad v+D^Tu+c\mathbf1=-f,
 \qquad a_i=\sum_j D_{ij}Z_{ij},\quad f_j=\sum_i D_{ij}Z_{ij}.
\]
Hence $|c|\le\|Z\|_{\max}$. On centered vectors the inverse of $I-DD^T$ has sup norm $O(\ell_n/(1-\rho_D))$, by summing the geometric series with term bounds $\min(1,\sqrt n\,\rho_D^{2r})$. Eliminating $v$ after projecting gives the same factor times $O(\|Z\|_{\max})$ for $\|u\|_\infty$, and likewise for $v$. In the first case the inversion factor is $O(A\ell_n^2)$, so (3) of Part III gives $\|W(D)-\mathbf1\mathbf1^T\|_{\max}=o(A^{-1/4})$. In the second it is $O(\ell_n)$, and the fixed-gap bound gives $O(\ell_n\sqrt{b/k}\,\ell_n^5)=o(1)$. In either case the entrywise error in $\mathcal M(D)-D$ is at most $o(\delta)C$ on the whole box. Consequently
\[
 D\longmapsto C+D-\mathcal M(D)
\]
maps this convex set into itself for all sufficiently large orders, including at zero entries of $C$. It preserves the line sums and is continuous, so Brouwer gives a fixed point. The uniform estimate for $W$ gives the sharper entrywise closeness claimed. This proves (6).

\section{Two-sided averaging with a retained square-mass cost}

The following construction is used twice. Assume $\|B\|_F^2\le C_1(b+\ell_n)$ and choose
\[
 T\ge C_2\ell_n/k
\]
where $C_2$ is sufficiently large in terms of $C_1$.

Choose real numbers $p_i,q_j\ge1$ solving
\[
 p_i=\max\left(1,\sqrt{\frac1T\sum_j B_{ij}^2/q_j}\right),\qquad
 q_j=\max\left(1,\sqrt{\frac1T\sum_i B_{ij}^2/p_i}\right).
 \tag{7}
\]
These equations define a continuous self-map of the box $[1,\max(1,T^{-1/2})]^{2n}$, hence have a solution. Put $P_i=\lceil p_i\rceil$, $Q_j=\lceil q_j\rceil$. Each row with $p_i>1$ is grouped with $P_i-1$ distinct donor rows of squared norm at most $T$ and $p=1$. Use disjoint groups, and do the same with columns independently. Let $R,S$ be the unions of the nonsingleton row and column groups, $r=|R|$, $s=|S|$. By (7)
\[
 r\le 2\sum_{p_i>1}p_i^2\le2\|B\|_F^2/T
\]
and likewise for $s$. At most $\|B\|_F^2/T$ rows have squared norm above $T$, and all the others have $p=1$. Take $C_2$ large enough that $\|B\|_F^2/T\le n/20$. Thus donors can be chosen from at least $19n/20$ eligible lines on each side.

Let $U$ result from equal averaging within every group, which can be implemented by pair averages. Indeed, having averaged the first $a-1$ rows, mix the remaining row successively with those copies using parameters $1/a,1/(a-1),\ldots,1/2$. Each operation fixes one more row at the target mean. Averaging contracts the operator norm on centered matrices and the Frobenius norm. Off $R$ and $S$ simultaneously the entries are unchanged. We claim
\[
 \max_{\rm lines}\|\text{line of }U\|_2^2\le 9T,\qquad
 \sum_{i\in R\ {\rm or}\ j\in S} U_{ij}^2\ge (r+s)T/32 .
 \tag{8}
\]
For a column group $G$, including singletons, $\sum_{j\in G}q_j\le 2|G|$. Therefore the squared norm of row $i$ after column averaging is at most $2\sum_j B_{ij}^2/q_j\le 2T p_i^2$ by weighted Cauchy--Schwarz. Averaging the row group divides this row's norm by $P_i$ and adds donor contributions of combined norm at most $\sqrt T$, since column averaging is contractive. This proves the upper bound, also for columns by symmetry.

For the lower bound select the column donors with the smallest scores among eligible columns, with scores
\[
 w_j=\sum_{i:p_i>1} B_{ij}^2/(P_i q_j).
\]
Their total score is at most half of $\sum_j w_j$ by the supply bound. Choose row donors independently by the transposed rule. Each column $j$ that is not a donor belongs to a group of size at most $2q_j$. By nonnegativity, summing over the rectangles of the partition gives
\[
 \sum_{i\in R,j} U_{ij}^2
 \ \ge\ \frac12\sum_{j\text{ not a donor}}w_j
 \ \ge\ \frac14\sum_{i:p_i>1}T p_i^2/P_i
 \ \ge\ rT/16.
\]
Indeed the squared sum of entries in a rectangle divided by its area gives its squared mass after averaging. Keeping the contribution of its distinguished row and distinguished column only can lower this value. The same argument for the other side proves (8). The score rule avoids losing the contribution of a large row whose entries are concentrated on prospective column donors.

\section{Excluding large entries in two stages}

We prove for every table satisfying (4) that
\[
 \|B-J\|_{\rm op}=o(1),\qquad \|B\|_{\max}=O(\sqrt{b/k}\,\ell_n^5).
 \tag{9}
\]
Write $a=r+s$, let $\Omega$ be the positive support of $B$ outside all the changed rows and columns, and note $|\Omega|\le nk$ by integrality. On that complement of the changed lines $U=B$.

\textbf{First stage.} Use $T=C_2\ell_n/k$ and set
\[
 A=n^{1/4},\quad R_0=1+R(U-J),\quad
 g=R_0/(A\ell_n),\quad C=(1-g)U+gJ .
\]
Stochasticity and Frobenius contraction imply $R_0=O(b+\ell_n)$ and $g=o(1)$. The line bounds follow from (8), while $R(C-J)=(1-g)^4 R(U-J)$. Apply the first case of (6). The total $D$-mass on $\Omega$ is at least $n-a-2gn$ by the relative estimate, since outside the changed lines and off $\Omega$ every $C$ entry equals $g/n$. Thus
\[
 \|D\|_F^2\ge b-2a/k-4gb+aT/128 .
 \tag{10}
\]
Here the first three terms follow from Cauchy--Schwarz on $\Omega$ or the tangent inequality $x^2\ge2x/k-1/k^2$, and the last from (8) and relative closeness. Use Part III, (3), (5)--(6) and $L(D-J)\ge(\|D\|_F^2-1)/2+R(D-J)/4$ to obtain
\[
 \log F(B)\ge\frac{b-1}{2}+\frac14 R(D-J)-2bg+
 a(T/256-1/k)-o(1).
\]
Here $bg=o(R_0)$, which need not a priori be $o(1)$. By the relative box estimate,
\[
 (1-g)R(U-J)^{1/4}\le R(D-J)^{1/4}+o(1).
\]
If $R(U-J)$ stayed bounded away from zero on any subsequence, the positive fourth-moment term would be at least a fixed positive multiple of $R_0$ along it. Since $a(T/256-1/k)\ge0$ for large orders, this contradicts the upper bound $(b-1)/2+o(1)$ following from (4). Thus $R(U-J)=o(1)$ and $\|U-J\|_{\rm op}=o(1)$. This part requires only that weaker upper bound and also applies with $U=B$ and $a=0$ for a binary near minimizer.

We now sharpen the cost for this \textbf{same} $U$, using $C=U$ without the $gJ$ term. The second case of (6) applies. In this paragraph $D$ denotes the new Gibbs weight matrix. Put
\[
 E=\|D\|_F^2-b+2a/k .
\]
The tangent argument on $\Omega$ gives
\[
 \sum_{\Omega}(D_{ij}-1/k)^2+
 \sum_{\Omega^c}D_{ij}^2\le E,\qquad E\ge aT/128.
 \tag{11}
\]
Indeed $D$ has the support of $U$ and the mass on $\Omega$ is at least $n-a$. Moreover
\[
 S(D)\le C(b/k+\sqrt T E)
\]
with an absolute constant. On $\Omega$ split at $D_{ij}=2/k$, and for the larger values use $D_{ij}^2\le4(D_{ij}-1/k)^2$. Elsewhere use $D_{ij}=O(\sqrt T)$ and (11). Applying the fixed-gap estimate in Part II gives
\[
 \log F(B)\ge\frac{b-1}2+\frac E2-\frac ak
 -O\!\left(b\ell_n^6/k+\sqrt T E\ell_n^3\right).
 \tag{12}
\]
Here $(b+\ell_n)^2\ell_n^4/n=O(b\ell_n^6/k)$. With (4), (11) and $kT\to\infty$ this forces
\[
 E=O(b\ell_n^6/k),\qquad a=O(b\ell_n^6).
 \tag{13}
\]
The same deductions from (11) through (13) apply whenever $C=U$ has centered operator norm $o(1)$, provided $C_2\ell_n/k\le T\le b\ell_n^{10}/k$.

To recover the original matrix, the squared mass of $U$ in the union of changed lines is $O(E)$ by (11) and relative closeness. The partition into rectangles giving $U$ has each area bounded by $(1+a)^2$. In any rectangle the sum of squares before averaging is at most the square of its sum by nonnegativity. The original squared mass on the changed lines is therefore $O((1+a)^2 E)=O(b^3\ell_n^{18}/k)=o(1)$. Elsewhere $B=U$. This proves $\|B-U\|_F=o(1)$, and hence operator flatness of $B$.

\textbf{Second stage.} Start again with $B$ and use $T=b\ell_n^{10}/k$. Its block averages automatically have centered operator norm $o(1)$ by contraction. Now (11)--(13) yield $a\le128 E/T=O(\ell_n^{-4})$, so $a=0$. In (7) all $p_i=q_j=1$, and every line of $B$ has squared norm at most $T$. This proves (9).

\section{Elimination of repeated entries}

Suppose an integer table satisfying (4) is nonbinary. Let $m_0=\max M_{ij}$ and let $f$ be its largest within-column gap, attained by $M_{ij}-M_{pj}$. Because each column has average at most one, $f\ge2$ and $f\ge m_0/2$. For $k<n$ a column containing the maximum also has a zero. When $k=n$ such a column has a zero as well if it contains an entry above one. Equality of row sums supplies $q\ne j$ with $M_{pq}-M_{iq}\ge1$.

Write $H=-(e_i-e_p)(e_j-e_q)^T/k$ and $B_t=B+tH$ for $0\le t\le1$. This is a nonnegative doubly stochastic segment, and (9) persists uniformly along it. Its squared Frobenius norm is $O(b+\ell_n)$. The derivative estimate (3) of Part II, Lemma 1 therefore gives
\[
 \log\frac{F(B+H)}{F(B)}
 =\int_0^1\langle B_t-J,H\rangle\,dt+o(m_0/k^2)
 =\frac{2-f-M_{pq}+M_{iq}}{k^2}+o(m_0/k^2)<0 .
\]
The strict inequality uses $f-1\ge f/2$. Each such step decreases the integer squared mass by at least two. It preserves (4), with the same upper bound, so the rule can be iterated until a binary table is reached. Assertion 1 follows.

\section{The minimum and stability}

For a minimizing binary table (9) and the fixed-gap estimate in Part II give (1), since $L(X)\ge(b-1)/2$ and $S(B)=b/k$. For a binary near minimizer satisfying only $\log F(B)\le (b-1)/2+o(1)$, use the first step up to (10) with $U=B$, $a=0$. Use the fourth-moment comparison immediately after (10), which requires only the weaker upper bound. It yields operator flatness. Thus (2) follows from the fixed-gap estimate and
\[
 \frac14\operatorname{tr}((XX^T)^2)\le L(X)-(b-1)/2
 \le \frac{\operatorname{tr}((XX^T)^2)}{4(1-\rho^2)} .
\]
Conversely (2) itself implies operator flatness, so the upper estimate proves sufficiency.

\section{Changing one matching}

Suppose $M$ is binary, $k<n$ and $\rho=o(1)$. A permutation matrix $Q$ disjoint from $M$ exists by regularity of the complement. Put $B=M/k$, $B'=(M+Q)/(k+1)$ and $H=B'-B$. Throughout the segment the centered operator norm is $o(1)$ since $\|H\|_{\rm op}\le2/(k+1)$, and the maximum entry is at most $1/k$. The entrywise absolute sum of $H$ is $2n/(k+1)$. Therefore
\[
 \log\frac{F(B')}{F(B)}
 =\frac12(\|B'\|_F^2-\|B\|_F^2)+o(n/k^2)
 =-\frac{n}{2k(k+1)}+o(n/k^2)
\]
by (3) of Part II, Lemma 1. The same conclusion holds if operator flatness was given at $B'$ instead. Add an arbitrary disjoint matching at a minimizer of degree $k$ and remove an arbitrary supported matching at a minimizer of degree $k+1$. The two inequalities give (3), including the endpoint $k=n-1$.

\subsection*{8.1 What follows from the fixed-gap literature}

The step for an \textbf{already flat binary input} also follows by a short argument from \href{https://hexagonmath.org/pdf/2612.02156v1\#page=18}{Pouly, Corollary 10.2, (10.3)--(10.4)}. We include this conditional derivation to separate that step from the proof that minimizers have the required flatness. The latter is not assumed in \S{}\S{}2--7. This alternative uses the cited preprint as an input, and the preceding proof of \S{}8 does not require its corollary.

Use $D=B-J$ and $D'=B'-J$, writing $\Delta$ for the change from $D$ to $D'$. Suppose only that $k<n$, $k\ge C\log^6(en)$ with sufficiently large fixed $C$, and $\|D\|_{\rm op}=o(1)$. The two endpoints meet the fixed-gap hypotheses for large $n$. We have
\[
 \|\Delta D\|_{\rm op}\le 2/(k+1),\qquad
 \|\Delta D\|_F^2=n/[k(k+1)],\qquad
 \sum_{ij}|\Delta D_{ij}|=2n/(k+1).
\]
Each row and column of the change has Euclidean norm $O(1/k)$, while the original and final line norms are $O(k^{-1/2})$. In the notation of that corollary let
\[
 R=D(I-D^TD)^{-1},\quad H_0=RD^T,\quad K_0=R^TD,\quad
 u=\operatorname{diag}H_0,\quad v=\operatorname{diag}K_0,\quad h=\operatorname{tr}H_0 .
\]
For $T=R,H_0,K_0$ the bounded inverses and the formula for their difference give
\[
 \|T\|_F=O(\sqrt{n/k}),\quad \|T\|_{\max}=O(1/k),\qquad
 \|\Delta T\|_F=O(\sqrt n/k),\quad \|\Delta T\|_{\rm op}=O(1/k).
\]
For the entry bound on $R-D$, use its factorization as $D(I-D^TD)^{-1}D^TD$ and the two line norms. For $H_0=D(I-D^TD)^{-1}D^T$ and its column counterpart, changing one endpoint of a diagonal entry costs $O(k^{-3/2})$ and changing the inverse costs $O(k^{-2})$. Thus $\|\Delta u\|_2+\|\Delta v\|_2=O(\sqrt n/k^{3/2})$.

The elementwise cubic sums in (10.3) change by $O(n/k^{5/2})$ using the product of the entry bound and the two Frobenius bounds, one on the difference. The diagonal squares and bilinear terms have the same change by Euclidean and operator norms. In (10.4), $h=O(n/k)$, $\Delta h=O(n/k^{3/2})$ and $\Delta\operatorname{tr}(H_0^2)=O(n/k^{3/2})$. The combined change of all corrections is $O(n/k^{5/2}+k^{-3/2})=o(n/k^2)$, and each endpoint error is $O(n/k^3)$.

Finally the determinant term $L$ has gradient $R$ on centered directions. Along the segment its difference from the linear gradient $D$ has entry bound $O(\rho_*/[k(1-\rho_*^2)])$, where $\rho_*=o(1)$ is the maximum operator norm along the segment. Multiplying by $\sum|\Delta D_{ij}|$ gives $o(n/k^2)$. The quadratic term alone yields $-n/(2k(k+1))$. The coarser value error $O(n/k^2)$ of a fixed-gap approximation by itself would not justify this subtraction. Nor does this alternative establish flatness of unknown extremizers down to the logarithmic degree range.

\section{Designs and integer competitors}

The binary assertion is proved in Part IV. To see the last integer assertion, suppose that a nonbinary integer table has permanent at most that of a design. It satisfies (4), so apply the strictly decreasing procedure of Section 6. The terminal binary table must be a design by the binary assertion. The final switch saved at least $1/(2k^2)$ in log permanent for all sufficiently large orders, uniformly by the derivative estimate. By the comparison of two designs in Part IV the log permanent spread among designs is $o(1/k^2)$. This contradicts the initial inequality and completes the proof. $\square$

These arguments do not address all sparse degrees or provide finite order cutoffs. In particular the adjacent-difference conclusion is separate from earlier sparse and dense results such as \href{https://doi.org/10.1080/03081080600562670}{Wanless (2007)}. No priority claim is made.

\division{Part II}{Connected expansions and centered derivatives}{II \enspace / \enspace CONNECTED EXPANSIONS}
This part supplies estimates used in the extremal argument in Part I and the Ryser comparison in Part IV. Constants may depend on the fixed exponent margin and the constants in the hypotheses. The two ranges below are different. No numerical threshold for the order is asserted.

\section{Two parameter ranges}

Use $J=\mathbf1\mathbf1^T/n$, $P=I-J$, $d_n=n!/n^n$, $F(B)=\operatorname{per}(B)/d_n$. For a doubly stochastic $B$ let $X=B-J$, $\rho=\|X\|_{\rm op}$ and
\[
 L(X)=\frac12\sum_{\ell\ge1}\frac{\operatorname{tr}((XX^T)^\ell)}{\ell},
 \qquad Z(B)=P(\nabla\log F)(B)P .
\]
The derivative here is that of the polynomial's logarithm evaluated at a positive permanent, including at boundary matrices. Write $\|H\|_{\max}=\max_{ij}|H_{ij}|$, $S(B)=\sum_{ij}B_{ij}^3$ and
\[
 A=n^{1/5},\qquad \ell_n=\log(en),\qquad g=(A\ell_n)^{-1}.
\]
In the \textbf{fixed-gap} argument let $0<\epsilon<1/4$ and $n^{3/4+\epsilon}\le k\le n$. In the \textbf{auxiliary shrinking-gap} argument of this part alone take $0<\epsilon<1/5$ and $n^{4/5+\epsilon}\le k\le n$. In both cases $b=n/k$. Only in the auxiliary argument do we require $b\le A n^{-\epsilon}$. The main proof uses the fixed-gap part and the adaptive fourth-moment estimate in Part III in place of this auxiliary argument.

\textbf{Lemma 1.} Suppose $\|B\|_F^2=O(b+\ell_n)$.

\par\noindent\textbullet\enspace \textbf{Shrinking gap.} If $\rho\le 1-g/3$ and every row and column of $B$ has squared norm $O(\ell_n/k)$, then
\[
 \log F(B)=L(X)+o(1),\qquad \|Z(B)\|_{\max}=o(g/\ell_n).
 \tag{1}
\]
\par\noindent\textbullet\enspace \textbf{Fixed gap.} Suppose $\rho\le 3/4$ and $\eta=\|B\|_{\max}=O(\sqrt{b/k}\,\ell_n^5)$. Then
\[
 \log F(B)=L(X)+O\!\left(S(B)\ell_n^3+(b+\ell_n)^2\ell_n^4/n\right),
 \qquad \|Z(B)\|_{\max}=O(\eta).
 \tag{2}
\]
In (2) the error is $o(1)$. If also $\rho=o(1)$ then
\[
 \|Z(B)-X\|_{\max}=o(\eta).
 \tag{3}
\]
All estimates are uniform in the sequential sense.

The distinction matters for integer tables. A bound on the squared line norms at the shrinking gap allows individual entries of order $\sqrt{\ell_n/k}$. In the fixed-gap estimate even larger entries are allowed.

\section{A polynomial cutoff}

Let $\sigma_j(X)$ sum the permanents of all $j$-by-$j$ submatrices, including $\sigma_0=1$. Put $a_j=(n)_j/n^j$ for falling factorials. The two polynomial series in use are
\[
 R_X(z)=\sum_{j=0}^n\sigma_j(X)z^j,\qquad
 F(J+zX)=\sum_{j=0}^n a_j^{-1}\sigma_j(X) z^j.
\]
We take $u=g/3$ in the shrinking-gap case and $u=1/4$ otherwise. In either case set
\[
 N=\left\lceil (b+\ell_n)\ell_n^2/u\right\rceil .
\]
For sufficiently large $n$ the absolute tail above $N$ in either polynomial at $z=1$ is $O(n^{-30})$, also after differentiating in any real centered direction of Frobenius norm at most one. In the auxiliary case $N=O(A^2\ell_n^3)$. At fixed gap $N=O((b+\ell_n)\ell_n^2)$ with $b\le n^{1/4-\epsilon}$. Thus $N^2/n=o(1)$ in both ranges.

One route uses \href{https://hexagonmath.org/pdf/2612.02156v1\#page=6}{Pouly, Theorem 2.1, inequality (2.1)}. On $|z|=1+u/8$, applied to $zX$, the log of that upper bound is $O((b+\ell_n)\ell_n)$. Indeed the small squared singular values contribute $O(\|X\|_F^2)$ and the remaining $O(\|X\|_F^2)$ terms cost $O(\ell_n)$ each. The estimate persists for $X+tH$, $|t|\le u/8$ and $\|H\|_F\le 1$, with centering. Coefficient extraction gives the tail. We detail an alternative below so the shrinking-gap argument can also be checked independently of that recent preprint.

\subsection*{Alternative derivation using the Gaussian method}

We give the coefficient representation explicitly, following the Gaussian approach of the Davis project [D]. For a centered real matrix with reduced singular value decomposition $X=U S W^T$, let $Z$ be a vector of independent standard proper complex Gaussians with component density $\exp(-|z|^2)/\pi$. With $e_j$ the elementary symmetric polynomial, Wick pairing gives
$
 \sigma_j(X)=\mathbb E\left[e_j(U\sqrt S Z)\overline{e_j(W\sqrt S Z)}\right].
$
Indeed the mixed covariance is $X$, so each pair of subsets contributes its submatrix permanent. Cauchy--Schwarz gives the geometric-mean bound using $U S U^T$ and $W S W^T$. The nonzero singular directions are orthogonal to the constant vector. For a positive semidefinite covariance the coefficients are expectations of squared moduli, and mixed degrees vanish by circular symmetry. We need the bounds for a real centered matrix of squared Frobenius norm $O(b+\ell_n)$ and operator norm at most $1-u/2$. The Gaussian representation there bounds $|\sigma_j|$ by the geometric mean of the corresponding coefficients of two centered positive semidefinite matrices $C$, with the original singular values as eigenvalues. Their coefficients are nonnegative. It thus suffices to treat
\[
 f(t)=\sum_j \sigma_j(C)t^j=\mathbb E\prod_i |1+(\sqrt{tC}\,G)_i|^2
\]
for a standard proper complex Gaussian $G$.

For $t=1+u/8$, split $\sqrt{tC}\,G=x+Y$ at a sufficiently small \textbf{constant} eigenvalue of $C$, putting the larger modes in $x$. Conditional on $x$, the smaller part has covariance $E$ with $\tau=\|E\|_{\rm op}$ small, $V=\|E\|_F$, and $Ex=0$. We claim
\[
 \mathbb E_Y\prod_i|1+x_i+Y_i|^2\le
 \exp(\|x\|^2+O(1+V^2)).
 \tag{4}
\]
Here both vectors have coordinate sum zero and $Y$ has mean zero. Write $q(z)=|z|^2-h(z)$, with
\[
 h(z)=\log\left(w+(1-16w)_+^6/64\right)-2\Re z,\qquad w=|1+z|^2 .
\]
Then $q\ge0$, by $\log w\le w-1$ and the direct bound on the regularized region. Bounded Hessian implies $|\nabla q|^2\le Cq$ by taking a step opposite the gradient. The Laplacian of $h$ vanishes outside $|1+z|\le1/4$. At $x_i$ with $|1+x_i|\le 1/2$ we have $q(x_i)\ge c>0$. At all other $x_i$ the probability that the Gaussian displacement reaches the support of $\Delta h$ is $O(v_i)$ at every variance between $0$ and $v_i=E_{ii}$, by the second moment bound.

With $H=\sum_i h(x_i+Y_i)$ and $Q=\sum_i q(x_i)$, Gaussian variance interpolation thus gives
\[
 \mathbb E H\le\|x\|^2-Q+O(\tau Q+V^2).
\]
In standard real Gaussian coordinates the squared norm of $\mathbb E\nabla H$ is $O(\tau(Q+V^2))$. Indeed the linear map to $Y$ has norm $O(\sqrt{\tau})$, its transpose annihilates the real representation of $x$, and the coordinatewise Taylor error in the expected gradient of $h$ is $O(v_i)$ by bounded third derivatives. The Hessian has operator norm $O(\tau)$ and Frobenius norm $O(V)$, by sandwiching the block diagonal Hessian of the summands between covariance factors and using Schatten Hölder. Gaussian Poincaré then gives $\mathbb E\|\nabla H\|^2=O(\tau Q+V^2)$.

For completeness, $\|\nabla H\|$ is $O(\tau)$-Lipschitz, so standard Gaussian concentration gives $\log\mathbb E\exp(\|\nabla H\|^2)\le C+2\mathbb E\|\nabla H\|^2$ for small enough $\tau$. Gaussian log-Sobolev and the entropy variational inequality applied to $\exp(sH)$ give, for $p(s)=\log\mathbb E e^{sH}$ and $0<s\le1$,
\[
 sp'(s)-p(s)\le\frac{s^2}{2}
 \big(\log\mathbb E e^{\|\nabla H\|^2}+sp'(s)-p(s)\big).
\]
Integrate the resulting upper bound for $(p(s)/s)'$. The negative $-Q$ absorbs $O(\tau Q)$, proving (4).

There are $O(b+\ell_n)$ large modes. Integrating $\exp(\|x\|^2)$ costs at most $(C/u)^{O(b+\ell_n)}$. Hence $\log f(1+u/8)=O((b+\ell_n)\ell_n)$. For $j\le nu/64$ use $a_j\ge(1-u/64)^j$ to bound the normalized coefficient by $\exp(O((b+\ell_n)\ell_n)-cuj)$.

For $j>nu/64$, put $Q_0=\sum \lambda_i|G_i|^2$ in eigen-coordinates of $C$. The arithmetic-geometric mean bound gives, for every $t>0$,
\[
 f(t)\le\mathbb E(1+tQ_0/n)^n\le
 \mathbb E e^{Q_0/r}\sum_{m=0}^n a_m (rt)^m,\qquad r=1-u/4.
\]
The log of the prefactor is $O(\sqrt{n(b+\ell_n)}\,\ell_n)$ by Cauchy--Schwarz on $\sum\lambda_i$ and the Gaussian moment formula. Choose $t=n/(r(n-j))$ for $j<n$ or take $t\to\infty$ for $j=n$. The $j$th term is maximal by consecutive ratios. The coefficient after division by $a_j$ is thus at most $(n+1)r^j$ times that prefactor. Here
\[
 \sqrt{n(b+\ell_n)}\,\ell_n=o(nu^2)
\]
by $b\le n^{1/5-\epsilon}$ when $u=g/3$, or by $b\le n^{1/4-\epsilon}$ when $u=1/4$. This proves more than the required tail. For a real centered perturbation $tH$ on $[-u/8,u/8]$ these coefficient estimates remain valid uniformly. Markov's polynomial derivative inequality costs at most $8n^2/u$ at the origin, still harmless. This finishes the alternative proof.

\section{Connected coefficients}

Work modulo $z^{N+1}$, with $\|f\|_*=\sum_{j\le N}|[z^j]f|$. By inclusion-exclusion on repeated row and column indices, $\sigma_j$ is a sum over pairs of partitions of the $j$ labeled positions, divided by $j!$. A pair forms a bipartite multigraph with an edge for each position and a vertex for each block. At each vertex of degree $a$ the multiplier is $(-1)^{a-1}(a-1)!$. The matrix weight $W_X(G)$ sums the product of the corresponding $X$ entries over unrestricted labels of the vertices. Labels may coincide. A leaf annihilates the weight. Connected components multiply, and distributing labeled edges among them proves that $\log R_X$ consists exactly of the connected terms with the same coefficients. This is a formal logarithm.

All degree-two components yield the cycle series
\[
 C_X(z)=\sum_{\ell\ge1}\frac{\operatorname{tr}((XX^T)^\ell)}{2\ell}z^{2\ell}.
\]
Indeed on $2\ell$ positions the two alternating pairings giving one cycle have $(2\ell)!/(2\ell)$ ordered choices. Write $U_X=\log R_X-C_X$ in the truncated algebra.

For a connected noncycle let $d=$ edges minus vertices, so $d\ge1$. Suppressing degree-two vertices leaves $v\le 2d$ vertices of degree at least three and $e=v+d\le3d$ paths, including possible loops. Put $h=2d-v$, so $e=3d-h$. A path of length $t$ evaluates to a kernel $K_t$, the appropriate alternating product of $X$ and $X^T$. Equivalently it is an alternating stochastic product minus $J$, so all absolute line sums are at most two. A \textbf{short} path has length one. Write $s$ for the number of short paths.

The following counting convention includes all symmetry factors. For specified $d,v$, the total absolute coefficient before choosing path lengths is at most $(Cd)^d$. To see this, label the $v$ vertices, choose their two colors, and give vertex $i$ a list of $a_i$ slots, with $a_i\ge3$ and $\sum a_i=2e$. Pair the slots and assign a positive length to each pair, allowing incompatible colors for an upper bound. Order the edges of each path by starting at a prescribed one of its two slots. Then assign the $j$ distinct edge labels. Dividing by $v!\prod_i a_i!$ removes the choices of vertex names and slot orders. This also handles loops, whose incident labeled ends are distinct, since a length-one loop is impossible. The $j!$ cancels the series denominator and internal degree-two multipliers have modulus one. Consequently an upper bound is
\[
 \frac{2^v}{v!}(2e-1)!!\sum_{\sum a_i=2e}\prod_i a_i^{-1}
 \le C^d d^d.
\]
The number of compositions costs only $C^d$, and $e^e/v^v\le C^d d^d$ since $e=v+d$. Selecting the $s$ short paths and summing over $v,s$ can be absorbed in $C^d$.

It suffices to consider $j\le dH_0$ for $H_0=C_0\ell_n/u$ with a sufficiently large absolute $C_0$. Indeed
\[
 |(K_t)_{ij}|\le \rho^{(t-2)_+}
\]
by endpoint norms. The sum over high labels costs $n^{2d}$. For a derivative in direction $P e_i e_j^T P$ split the marked path on either side of the marked edge, losing at most three further powers of $\rho$ and allowing $j$ choices. With at most $(N+1)^{3d}$ length choices the total omitted norm in $U_X$ and these derivatives is $O(n^{-30})$, by increasing $C_0$. Hence, setting
\[
 H=\min(H_0,N/d),
\]
the remaining length choices cost at most $C^d H^{e-s}$. Indeed for $r=e-s>0$ they are bounded by $\binom{\lfloor dH\rfloor}{r}\le (\exp(1)dH/r)^r$ and $(d/r)^r\le C^d$. For $r=0$ there is just one choice.

\section{The shrinking gap and the short paths}

Here replace $\epsilon$ locally by $\epsilon/2$ to absorb $\ell_n$ in the line-norm hypothesis. Put $m=C A^{-4}n^{-\epsilon}$ large enough to bound all squared line norms of $B$. Kernel entries have modulus at most $\sqrt m$ on short paths and $m$ on all others. Write $q$ for the cycle rank of the subgraph of short paths, counting isolated vertices by the convention $q=s-v+\#\text{components}$. We have
\[
 q\le d+1,\qquad 2q\le s+h
 \tag{5}
\]
except possibly for the second bound on the graph consisting of three short parallel edges. Indeed the first bound is the cycle rank of the full core. For the second, take a nontrivial short component with $a$ vertices and $f$ short edges, and let $h'$ be its sum of full degrees minus three per vertex. We need $f\le 2a-2+h'$. For $a\ge4$ this follows from $2f\le 3a+h'$. For $a=3$ it follows by rounding if $h'=0$ and directly otherwise. For $a=2$ the same reasoning works unless $h'=0$ and $f=3$, which by connectedness exhausts the whole core. Sum over components.

Put $p=(q-1)_+$. We claim that each weight satisfies
\[
 |W_X(G)|\le C^d(b+\ell_n)m^{d-p/2}.
 \tag{6}
\]
Take a maximal short forest, extend it to a spanning tree, and put one extra edge back, short if available. Exactly $p$ short edges remain outside the resulting unicyclic graph. Bound the $d$ outside edges in maximum norm. Strip tree branches by the line-sum bound two. On the cycle of length at least two in the core, bound two absolute kernels in Frobenius norm by $\|X\|_F$ each and the others in operator norm by two, using the trace bound. A loop has original length at least two, and the sum of the absolute values of its diagonal is at most $\|X\|_F^2$ by splitting the path in two and using Cauchy--Schwarz. This proves (6).

A derivative in a direction $P e_i e_j^T P$ is a sum over $j_{\rm deg}$ choices of marked edge, where $j_{\rm deg}$ denotes the series degree. Each summand is bounded by
\[
 C^d m^{d+1/2-q/2}.
 \tag{7}
\]
If the marked path joins distinct high vertices, its replacement is an outer product of two vectors with absolute sums at most two, obtained by propagating $P e_i,P e_j$ along the remaining path segments. Keep both endpoint labels as roots. Delete the path and choose a spanning forest with one root per tree, maximizing its short edges. This is a spanning tree after identifying the two roots. There are $d+1$ edges outside it, at most $q+1$ short, since deleting a path cannot increase short cycle rank and identifying two vertices increases it by at most one. Sum the forest towards its roots. For a marked loop there is only one root, but one propagated vector has a segment of positive length and hence maximum norm at most $\sqrt m$. There are $d$ outside edges of which at most $q$ are short. Both bounds give (7). These arguments apply also to bridges, since after deletion every component contains a root.

For the exceptional triple in (5), (6) gives $O((b+\ell_n)\sqrt m)$ and the derivative is $O(m)$ by direct inspection. For all other terms the count of Section 3 multiplied by (6) or (7) yields
\[
 \|U_X\|_*=o(1),\qquad
 \|\partial_{P e_i e_j^T P} U_X\|_*=o(g/\ell_n).
 \tag{8}
\]
We give the two summations explicitly.

\par\noindent\textbullet\enspace For bounded $d$, use $H\le C A\ell_n^2$, $e-s=3d-h-s$ and (5). Ignoring a fixed power of $\ell_n$, (6) with its count costs at most
\[
 C_d (b+\ell_n) A^{-d} n^{-\epsilon d/2}.
\]
Here $p\le d$ and $2p\le h+s$. The derivative, including at most $dH$ marks, costs at most $C_d A^{-d-1} n^{-\epsilon d/2}$ up to logarithms, using $q\le d+1$ and $2q\le h+s$.
\par\noindent\textbullet\enspace For unbounded $d$ use (6) for both bounds with a polynomial prefactor, since (7) is no larger in its power of $m$. From $d\le N/H$ the factor to sum, up to that prefactor, is at most
\[
 (CN)^d m^{d-p/2} H^{2d-h-s}.
\]
If $2d-h-s\ge0$, insert $H\le C A\ell_n^2$ and use $2p\le h+s$. Otherwise insert $H\ge1$ and $p\le d$. Both give at most $(C\ell_n^7 n^{-\epsilon/2})^d$. The omitted prefactor can be bounded by $O(n^3)$, including the mark. Choose a sufficiently large fixed starting $d$ depending on $\epsilon$ and sum the geometric series. This part can be made $O(n^{-30})$.

\section{Fixed gap and a cubic error}

Here all path entries have modulus at most $\eta$ since a stochastic product with first factor $B$ or $B^T$ has this entry bound and $\eta\ge1/n$. The same rooted forest argument gives $C^d\eta^{d+1}$ for a marked summand. For a loop the nonempty propagated segment furnishes the extra $\eta$.

For unmarked diagrams we will use
\[
 |W_X(G)|\le C^d S(B)\eta^{d-1}.
 \tag{9}
\]
Keep a spanning tree and two extra edges, bounding the rest by $\eta^{d-1}$. Take absolute values of the retained path kernels. Strip tree branches, costing at most $2^{O(d)}$. The remaining bicyclic graph, after suppressing degree-two vertices again, has one of three shapes. It consists of three paths between two vertices, two loops at one vertex, or two loops joined by a path. This follows by summing degrees minus two, which gives two.

A product $K$ of absolute kernels over any remaining path has absolute line sums $\le 2^{O(d)}$ and
\[
 \sum_{ij}|K_{ij}|^3\le C^d S(B).
\]
For an individual kernel this follows by propagation with stochastic matrices, Jensen and $\sum |X_{ij}|^3\le 4(S(B)+1/n)\le 8S(B)$. For the product use the row and column sum bounds and weighted Jensen. Three paths between two vertices now give (9) by Hölder. For a loop, split at an internal original vertex, using $|K_t|\le |K_a||K_{t-a}|$ entrywise if a kernel must be split. The resulting diagonal vector has squared Euclidean norm $\le C^d S(B)$ by Cauchy--Schwarz, since each half satisfies
\[
 \sum_i\Big(\sum_j |K_{ij}|^2\Big)^2
 \le \max_i\sum_j |K_{ij}|\ \sum_{ij}|K_{ij}|^3,
\]
and likewise for columns. The two loop vectors pair either directly or through a kernel of operator norm at most $2^{O(d)}$. This proves (9) in every case.

Here $H_0=O(\ell_n)$, $N=O((b+\ell_n)\ell_n^2)$ and $\eta N\ell_n^3$ tends to zero by a fixed power of $n$. Indeed $\eta=O(b\ell_n^5/\sqrt n)$, and both $\eta N\ell_n^3$ and $\eta(b+\ell_n)\ell_n^3$ tend to zero by $b^2/\sqrt n\le n^{-2\epsilon}$. Summing the counts with $d^d\le dN^{d-1}$ gives
\[
 \|U_X\|_*=O(S(B)\ell_n^3),\qquad
 \|\partial_{P e_i e_j^T P} U_X\|_*=O(\eta^2\ell_n^4).
 \tag{10}
\]
The second sum allows $dH_0$ marks. The first bound is $o(1)$ because $S(B)\le\eta\|B\|_F^2$.

\section{Restoring factorial weights and differentiating}

The cycle series has nonnegative coefficients and value $L(X)$ at one. Its exponential has absolute tail $O(n^{-30})$ above $N$ at one. Indeed at $1+u/8$ its log is $O((b+\ell_n)\ell_n)$ by the same spectral split as in Section 2. Also $a_j^{-1}=1+O(N^2/n)$ for $j\le N$. In the truncated algebra $R_X=\exp(C_X)\exp(U_X)$. Thus $\|R_X\|_*\le e^{L(X)+o(1)}$ and, after applying the weights and the tail estimate of Section 2,
\[
 F(B)=e^{L(X)}
 \left(1+O(\|U_X\|_*+N^2/n+n^{-30})\right).
 \tag{11}
\]
This proves the value estimates.

In direction $P e_i e_j^T P$ the degree $2r$ coefficient of $\partial C_X$ is $((XX^T)^{r-1}X)_{ij}$. For $r=1$ it equals $X_{ij}$. For $r\ge2$ it is bounded by $m\rho^{2r-3}$ in Section 4 and $\eta\rho^{2r-3}$ in Section 5 by endpoint norms. In particular $\|\partial C_X\|_*=O(\sqrt m+m/u)$ in the shrinking-gap case and $O(\eta)$ in the fixed-gap case. Use $\partial R_X=R_X(\partial C_X+\partial U_X)$, (8), (10), (11) and the weighted derivative tail from Section 2. Dividing by $F(B)$ gives the claimed centered derivative bounds in (1) and (2).

When $\rho=o(1)$, the part of $\partial C_X$ beyond $X_{ij}z^2$ has norm $o(\eta)$. The weighted sum of the coefficients of $z^2R_X$ through $N$ equals $(1+o(1))F(B)$ by (11), since the last two terms of $R_X$ can be discarded by the coefficient estimates of Section 2, which also hold above $N-2$. This proves (3) and Lemma 1. $\square$

The kernel summation at a shrinking gap and the marked versions are the parts needed here beyond the usual fixed-gap expansion. Related connected expansions appear in \href{https://arxiv.org/abs/1205.5723}{McCullagh} and \href{https://hexagonmath.org/pdf/2612.02156v1}{Pouly, Sections 6 and 10}. Their fixed-parameter errors are not used as uniform bounds in this note.

\division{Part III}{A fourth-moment estimate with a shrinking gap}{III \enspace / \enspace FOURTH-MOMENT ESTIMATE}
This is the analytic input for the first adjustment in Part I, \S{}\S{}3--5. Fix $0<\epsilon<1/4$ and $n^{3/4+\epsilon}\le k\le n$. The main result here is the value and derivative estimate (3). It requires no extremal conclusion about the underlying table. We use the connected expansion, counting and terminal coefficient transfer from Part II, without applying its auxiliary four-fifths hypothesis to this range.

Throughout this part put
\[
 A=n^{1/4},\quad b=n/k,\quad l=\log(en),\quad
 R(X)=\operatorname{tr}((XX^T)^2),\quad L(X)=-\tfrac12\log\det(I-XX^T).
\]
Here $R(X)$ is a scalar fourth moment. We retain $R_X(z)$ with a subscript for the matching polynomial of Part II. Other notation follows those notes.

\section{A fourth-moment bound on the positive semidefinite majorant}

For a real centered matrix $X$ let $a^2=\|X\|_F^2$ and let $m$ bound every squared row and column norm of $X$. Suppose $\|X\|_{\rm op}\le 1-u$ for $0<u\le1/2$. For $t=1+u/8$ we prove
\[
 \sum_{j=0}^n t^j a_j^{-1}|\sigma_j(X)|
 \le \exp\left(\frac{t^2a^2}2+
 C\big(1+\sqrt m\,a^2+R(X)\log(e/u)\big)\right).
 \tag{1}
\]
The coefficient weights are $a_j=(n)_j/n^j$. In comparison with \href{https://hexagonmath.org/pdf/2612.02156v1\#page=6}{Pouly, (2.2) and Sections 3--4}, the small-mode error uses the fourth spectral moment and the largest squared line norm. We give the proof of this refinement. The main observation is a cancellation in the cubic trace of a real quadratic tilt. The Gaussian representation, splitting, radial loss and quadratic tilt are prior techniques.

By the Gaussian coefficient representation in Part II, \S{}2, each absolute coefficient is bounded by the geometric mean of the coefficients for $C_1=(XX^T)^{1/2}$ and $C_2=(X^TX)^{1/2}$. These are nonnegative. Cauchy--Schwarz reduces (1) to $F(J+t C_i)$ for $i=1,2$. Write $C$ for either. If $Z$ is a mean-zero proper complex Gaussian vector with covariance $J+tC$, Wick pairing gives
\[
 F(J+tC)=\frac{n^n}{n!}\mathbb E\prod_i |Z_i|^2 .
\]

\subsection*{Small covariance with an orthogonal shift}

For a positive semidefinite real symmetric $V$ of sufficiently small norm $\tau$, let $Y$ be a mean-zero proper complex Gaussian with covariance $V$. For deterministic complex $h$ with $Vh=0$ put $D_h=\sum_i(|h_i|-1)^2$, $v_i=V_{ii}$ and $w_i=(V^2)_{ii}$. We claim
\[
 \log\mathbb E\prod_i |h_i+Y_i|^2
 \le \|h\|^2-n-cD_h+\tfrac12\operatorname{tr}V^2+
 C\left(1+\operatorname{tr}V^4+\sum_i v_iw_i\right).
 \tag{2}
\]
Use a smooth majorant $f(z)$ of $\log|z|^2$, agreeing with it for $|z|\ge1/2$, with
\[
 f(z)\le |z|^2-1-\tfrac14(|z|-1)^2 .
\]
For example on $|z|<1/2$ use a smooth radial interpolation to the constant $-5/4$ near zero. Both interpolated functions satisfy the upper inequality there, by $2\log r\le 2(r-1)$ for the logarithm. All positive-order derivatives are bounded. Write $d_i=||h_i|-1|$. Then $|\nabla f(h_i)-2h_i|\le C d_i$ and $M_i=\nabla^2 f(h_i)$ has norm $\le2+C\min(d_i,1)$ and is traceless if $d_i<1/2$.

Write $Y=B_0 g$ in real pairs for a real standard Gaussian $g$, so $K=B_0B_0^T$ has blocks $V_{ij}I_2/2$. Let $M$ be block diagonal with blocks $M_i$, and $T=B_0^T M B_0$. Tilt the Gaussian density by $\exp(g^TTg/2)$. The new covariance is $\Sigma=(I-T)^{-1}$, and the logarithm of the normalizer is
\[
 \tfrac12\operatorname{tr}T+\tfrac14\operatorname{tr}T^2+
 \tfrac16\operatorname{tr}T^3+O(\operatorname{tr}V^4).
\]
This follows by expanding the log determinant, using $\|T\|_{\rm op}=O(\tau)$ and $\|T\|_{S_4}^4=O(\operatorname{tr}V^4)$ by Schatten Hölder. The first trace is $O(\tau D_h)$, since only $d_i\ge1/2$ contribute. Expanding $\operatorname{tr}(MKMK)$ gives
\[
 \operatorname{tr}T^2\le2\operatorname{tr}V^2+C\sum_i d_i w_i
 \le 2\operatorname{tr}V^2+\delta D_h+C_\delta\operatorname{tr}V^4
\]
for arbitrary $\delta>0$, using $\sum_i w_i^2\le\operatorname{tr}V^4$.

For the third trace replace $M_i$ by zero on the exceptional set $d_i\ge1/2$. This changes $T$ by a matrix of rank $O(D_h)$ and norm $O(\tau)$, so the change to the cubic trace is $O(\tau^3 D_h)$ by telescoping. Every surviving real symmetric traceless plane matrix acts as $z\mapsto c_i\overline z$. The blocks of $K$ are scalar multiples of the identity. Each summand of the new trace $\operatorname{tr}(MKMKMK)$ is therefore the trace of an antilinear plane map and equals zero. In particular there is no general $\operatorname{tr}V^3$ cost at this step.

For completeness consider the remaining exponent under the tilted density, writing $g=\Sigma^{1/2}\xi$ with $\xi$ standard, $Y=B_0\Sigma^{1/2}\xi$ and
\[
 H=\sum_i(f(h_i+Y_i)-f(h_i))-\tfrac12Y^T M Y
\]
in real coordinates. The tilted covariance $K'=B_0\Sigma B_0^T$ is comparable to $K$ and satisfies $-C K^2\preceq K'-K\preceq C K^2$. Indeed $\Sigma-I=T+T\Sigma T$ gives $K'-K=KMK+KMK'MK$. The marginal covariance in plane $i$ is thus $v_iI_2/2+O(w_i)$ and $v_i^2\le w_i\le\tau v_i$. Set $U_0=\sum_i v_iw_i$.

Taylor expansion of $f$ through degree five yields
\[
 |\mathbb E H|\le C(\tau^2D_h+U_0).
\]
Odd moments vanish and the quadratic term was removed. In the fourth moment the isotropic covariance term is proportional to $v_i^2\Delta^2 f(h_i)$, zero if $d_i<1/2$ by harmonicity. The covariance change costs $O(v_iw_i)$ and the sixth-order remainder $O(v_i^3)$. Similarly, expanding the gradient through degree three in each plane gives, after subtracting $2h_i$, a mean of size $O(d_i+w_i+v_i^2)$. The order-two isotropic term involves $\nabla\Delta f(h_i)$, again zero away from the exceptional set. Since $B_0^Th=0$, this implies
\[
 \|\mathbb E\nabla_\xi H\|^2\le C\tau(D_h+U_0)
\]
using $w_i^2,v_i^4\le C v_i w_i$. If $M'$ is the change in block Hessian from $h$ to $h+Y$, then each block has norm $O(|Y_i|)$ and is uniformly bounded. Thus $\|\nabla_\xi^2 H\|_{\rm op}=O(\tau)$ and
\[
 \mathbb E\|\nabla_\xi^2 H\|_F^2
 \le C\,\mathbb E\operatorname{tr}(M'KM'K)
 \le C\,\mathbb E\operatorname{tr}((M')^2K^2)\le C U_0 .
\]
For the first inequality, write $K'=K^{1/2}B K^{1/2}$ on the range of $K$, with $0\preceq B\preceq CI$. This is possible even for singular $K$ because $K'\preceq CK$. For $A_0=K^{1/2}M'K^{1/2}$,
\[
 \operatorname{tr}(M'K'M'K')
 =\|B^{1/2}A_0B^{1/2}\|_F^2
 \le C^2\|A_0\|_F^2=C^2\operatorname{tr}(M'KM'K).
\]
Here $M'$ is symmetric and may be indefinite. The next inequality uses Frobenius Cauchy--Schwarz. Poincaré and the small-Hessian exponential estimate proved in Part II, Section 2 give $\log\mathbb E e^H\le\mathbb E H+C(1+\tau D_h+U_0)$. These applications also follow by truncation, since the exponent in standard coordinates has Hessian of arbitrarily small norm for small $\tau$ and at most quadratic growth. With $\delta$ and then $\tau$ sufficiently small, the radial loss in $\sum f(h_i)$ absorbs all the terms proportional to $D_h$. This proves (2).

\subsection*{Integration of the remaining modes}

Split $tC$ at the small constant cutoff of (2), taking $V$ to be the small modes. The large modes number $r=O(R(X))$ and have eigenvalues $s_j\le1-u/2$. Condition on their complex Gaussian coordinates $z_j$ and on the independent constant-mode coordinate $z_0$ of variance one. Their contribution is $h$, perpendicular to the small modes. Since $V^2\preceq t^2 C^2$ and $v_i^2\le w_i$, we have $\sum v_iw_i\le C\sqrt m\,a^2$, while $\operatorname{tr}V^4=O(R(X))$. Use (2) and Stirling. The factor $e^{\|h\|^2}$ cancels the constant-mode Gaussian decay, leaving the integral in $z_0$ bounded by
\[
 \int_0^\infty \exp\{-c(\sqrt{x+\sum_{j=1}^r|z_j|^2}-\sqrt n)^2\}\,dx=O(\sqrt n).
\]
Here $x=|z_0|^2$ and $D_h\ge(\|h\|-\sqrt n)^2$. This cancels the $O(n^{-1/2})$ prefactor from Stirling. Each remaining Gaussian integral costs $(1-s_j)^{-1}\le2/u$. Since $\operatorname{tr}V^2\le t^2a^2$, this proves (1).

\section{A fourth-moment-dependent cutoff}

\textbf{Adaptive estimate.} The following result is independent of the auxiliary shrinking-gap conclusion of Part II, Lemma 1. For a doubly stochastic table $B$ with $X=B-J$, suppose
\[
 \|B\|_F^2=O(b+l),\qquad
 \max_{\rm lines}\|\text{line of }B\|^2=O(l/k).
\]
Take $1\le R_0\le C(b+l)$, and assume
\[
 R(X)\le C R_0,\qquad
 \|X\|_{\rm op}\le 1-u,\qquad
 u=\frac{R_0}{3A l} .
\]
For large $n$ this gives $u<1/2$. We will prove
\[
 \log F(B)=L(X)+o(1),\qquad
 \|P(\nabla\log F)(B)P\|_{\max}=o(A^{-5/4}/l^2).
 \tag{3}
\]

Set $N=\lceil A l^4\rceil$ and take $m=A^{-3}n^{-\epsilon/2}$, which bounds the squared line norms for large $n$. The tails in Part II, Section 2 above $N-4$ now cost $O(n^{-30} e^{L(X)})$ in either polynomial. Indeed the exponent in (1) is at most $L(X)+O(R_0 l)$ since $ua^2=O(R_0)$, $\sqrt m\,a^2=o(1)$ and $a^2/2\le L(X)$. The factor $t^{-N+4}$ absorbs the error as $uN=(1+o(1))R_0l^3/3$. The same conclusion holds after centered differentiation in the indicated coordinate directions. Perturb $X$ by a real centered direction of Frobenius norm at most one times $|x|\le n^{-3}$, and apply (1) with $u/2$. The squared line norms remain $O(m)$, the Frobenius square changes by $o(1)$ and the fourth moment stays $O(R_0)$ by the Schatten triangle inequality. Apply the polynomial derivative inequality to each coefficient on this interval, losing only a polynomial factor, and sum the geometric majorant. For the cycle exponential the same tail bound follows because
\[
 C_X(1+u/8)\le L(X)+O(ua^2+R(X)\log(e/u)).
\]
To verify the last inequality, split the singular values at $1/2$. The small ones use the mean value theorem for $-\log(1-y)$, and the large ones number $O(R(X))$.

\section{Kernel estimates at this cutoff}

We use the expansion and counting of Part II, Sections 3--4 with its symbols $d,v,e,h,s,q,p$, respectively excess, number of high vertices, number of paths, degree surplus $2d-v$, number of length-one paths, their cycle rank, and $(q-1)_+$. In particular
\[
 e=3d-h,\qquad q\le d+1,\qquad 2q\le s+h
\]
apart from the last inequality on three short parallel edges. The latter diagram costs $O((b+l)\sqrt m)$ with derivative $O(m)$ directly, which suffices. All other diagrams have the same weight bounds as (6) and (7) in that note, and the same count
\[
 (Cd)^d H^{3d-h-s},\qquad H=\min(C_0 l/u,N/d).
 \tag{4}
\]
Degrees above $C_0 dl/u$ give $O(n^{-30})$ in total by the path decay argument there.

For all sufficiently large $d$ use $d\le N/H$ and bound the total (including derivatives) up to a polynomial prefactor by
\[
 (CN)^d m^{d-p/2}H^{2d-h-s}.
\]
If the exponent of $H$ is nonnegative, insert $H\le C A l^2$, using $2p\le h+s$ and $p\le d$. If it is negative use $H\ge1$. Respectively the powers of $A$ are at most $A^{3p/2-h-s}\le1$ and $A^{-2d+3p/2}\le1$. The remaining factor is at most $(C l^8 n^{-\epsilon/4})^d$. Thus beyond a sufficiently large fixed $d$ the entire tail is $O(n^{-30})$ even with the polynomial prefactor.

For fixed $d$, first consider unmarked weights with $h+s\ge1$. By (4) and the bound $(b+l)C^d m^{d-p/2}$ their total, ignoring fixed log powers, is at most
\[
 C_d A^{1+3p/2-h-s} n^{-\epsilon d/4}.
\]
The exponent of $A$ is nonpositive. Indeed if $p>0$, then $h+s\ge2p+2$.

When $h+s=0$ all paths have length at least two. If any path has length at most three, fixing its length saves one factor of $H$ in the upper bound, so the same conclusion follows with $p=0$. Otherwise in the unicyclic estimate of Part II, (6) every core kernel has Frobenius norm at most $\sqrt{R(X)}$. For a loop, split into two parts each of length at least two. The cycle thus costs $C^d R(X)$ instead of $C^d(b+l)$, and the total is bounded by
\[
 C_d R_0 m^d (A l^2/R_0)^{3d}=o(1).
\]
This is the point of tying the gap to $R_0$.

For a fixed $d$ with a mark, if its entire path has length at most three, there are only $O_d(1)$ possible marks for a given length choice on such paths. Use the old bound $C^d m^{d+1/2-q/2}$ per mark. With (4) the power of $A$ is at most $A^{-3/2+3q/2-h-s}\le A^{-3/2}$, up to logarithms. For longer marked paths the bound improves to
\[
 C^d m^{d+1-q/2}.
 \tag{5}
\]
Indeed one propagated vector traverses at least two edges and thus has maximum norm at most $m$, and the other has absolute sum at most two. If deletion of the path leaves a connected core, root at the latter vector, bound the former by $m$, and sum a maximal-short spanning tree. The $d$ nontree edges have at most $q$ short members. This also works for a loop. If deletion disconnects the graph, root the two components separately and use both absolute sums. There are $d+1$ nontree edges and again at most $q$ short members, since there was no identification of roots within a component. This proves (5). Allowing $O_d(A l^2)$ marked positions, the resulting power is at most $A^{-2+3q/2-h-s}\le A^{-2}$, up to logarithms.

Thus the truncated noncycle norm is $o(1)$ and its centered derivatives have norm $o(A^{-5/4}/l^2)$. The cycle derivative costs $O(\sqrt m+m/u)$, which satisfies the same bound. The argument of Part II, Section 6 now proves (3). The coefficient tails were estimated relative to $e^{L(X)}$, exactly the scale in that argument, and $N^2/n=o(1)$.

\section{Uniformity and use in the main proof}

For comparison let $l=\log(en)$, $P=I-J$ and $Z=P(\nabla\log F)P$. Degrees are cut off before evaluating truncated formal logarithms. Only the bound for the tails of the original series and its ordinary derivatives is stated below.

\textbf{Fixed gap (Part II, \S{}5).} Take $N=\lceil4(b+l)l^2\rceil$. The absolute tail is $O(n^{-30})$. Entrywise $Z=O(\eta)$ and $Z-X=o(\eta)$ if $\rho=o(1)$.

\textbf{Adaptive gap in (3).} Take $N=\lceil n^{1/4}l^4\rceil$. The tail is $O(n^{-30}e^{L(X)})$ and $Z=o(n^{-5/16}/l^2)$ entrywise.

The tail statement applies to the value and the first centered coordinate derivatives. The fixed-gap second directional derivatives needed for integer stability are treated separately in Part V, \S{}1. Here the coefficient norm $\|\cdot\|_*$ sums absolute coefficients through the cutoff. It is different from the matrix entry norm, Frobenius norm and operator norm. In the adaptive argument the coefficient error is \textbf{relative to} $e^{L(X)}$, which can grow rapidly. The leading series has size $e^{L(X)}(1+o(1))$ by the same transfer as in Part II, \S{}6. This is why the tail remains negligible after dividing by the permanent.

The smoothing parameter in Part I, \S{}5 is chosen from the averaged matrix. In particular $R_0$ need not be bounded. The estimate is uniform over $1\le R_0=O(b+l)$ and all matrices satisfying the fixed constants in \S{}2, including those in the small relative box used for Brouwer's theorem. The exponent $3/4$ is a sufficient threshold from these estimates. No sharpness or endpoint claim is made.

\division{Part IV}{Integer Gram defects and the design gap}{IV \enspace / \enspace DESIGN COMPARISON}
This part proves the design assertions in Part I. Its quantitative lower bound for the integer Gram defect is independent of the analytic argument.

\section{Statements and a discrete estimate}

Fix $0<\epsilon<1/4$. Use $n^{3/4+\epsilon}\le k<n$ as in Part I and assume a binary design $Y_0$ exists. Set
\[
 \lambda=k(k-1)/(n-1),\quad K=k-\lambda,\quad
 G=K I+\lambda\mathbf1\mathbf1^T,\quad
 J=\mathbf1\mathbf1^T/n,\quad P=I-J.
\]
Assume $0<\lambda<k$. The design condition is $Y_0 Y_0^T=G$, equivalently $Y_0^TY_0=G$ by restriction to the centered subspace. For another binary table $M$ of the same line sum, put
\[
 X=M/k-J,\quad Y=Y_0/k-J,\quad s=K/k^2,
\]
\[
 L=MM^T-G,\quad L'=M^TM-G,\quad
 E=XX^T-sP=L/k^2,\quad E'=X^TX-sP=L'/k^2,
\]
\[
 Q=\|L\|_F^2=\|L'\|_F^2,\qquad D^2=Q/k^4 .
\]

\textbf{Proposition.} For a binary nondesign the discrete bound
\[
 Q\ge 4(K-\sqrt Q),\qquad Q\ge4(\sqrt{K+1}-1)^2
 \tag{1}
\]
holds in all orders. In the stated asymptotic range every nondesign satisfying $\|X\|_{\rm op}=o(1)$ obeys
\[
 \log\frac{\operatorname{per} M}{\operatorname{per}Y_0}
 =\big(\tfrac14+o(1)\big)D^2 .
 \tag{2}
\]
For designs $Y_0,Y_1$ the absolute log ratio is $o(K/k^4)$ when $n-k\ge2$. Uniformly over \textbf{all} binary nondesigns, the log ratio to any design is at least $(1-o(1))K/k^4$. \textbf{If $n-k\ge2$}, every admissible single switch from a design gives a nondesign for all sufficiently large orders and increases the log permanent by $(2+o(1))K/k^4$. This establishes sharpness in order on these nontrivial sequences. \textbf{If $k=n-1$}, a legal switch preserves the design class and changes the log permanent by exactly zero.

\textbf{Proof of (1).} The two error matrices are integral, symmetric, with zero diagonal and zero line sums. Their norm equality follows from the common singular values of $X,X^T$. They satisfy $LM=ML'$. Let $a,a'$ count the nonzero rows of $L,L'$ respectively, transposing $M$ if needed so $a\ge a'$. Choose a nonzero row $u$ of $L$ with support of size $t\le Q/a$ by integrality and averaging. The row $uM$ is supported on at most $a'$ columns. As $u$ has sum zero, its scalar product with a binary vector is bounded by $\sqrt{t}\,\|u\|/2$, by centering that vector at $1/2$ on the support. Thus
\[
 (K-\sqrt Q)\|u\|^2
 \le\|uM\|^2\le a't\|u\|^2/4
 \le Q\|u\|^2/4 .
\]
Solving the quadratic in $\sqrt Q$ proves both bounds.

When $n-k=1$ every binary table is $\mathbf1\mathbf1^T-\Pi$ for a permutation matrix $\Pi$. A legal switch interchanges two missing positions, leaving another matrix of this form. Hence $K=1$ and $Q=0$. In particular $k^4/K$ times the log ratio is identically zero for this infinite family. The conditional statement about binary nondesigns is vacuous there. The supplementary endpoint check (\texttt{audit\_switch.py}) tests this family and a nontrivial control. Otherwise $h=n-k$ satisfies $h(h-1)\ge n-1$ by taking complements. Hence $K=kh/(n-1)$ tends to infinity, and
\[
 b=n/k=o(K),\qquad k\to\infty,\qquad b^3/k=o(1).
 \tag{3}
\]
Indeed $K\ge k/2$ for $k\le n/2$, while for $k>n/2$ we have $K\ge h/2$ and $b\le2$. In the full range $b^3/k=b^4/n\le n^{-4\epsilon}$, so every fixed logarithmic factor is harmless here. The binary comparison uses the fixed-gap cutoff in Part II \S{}2. It requires no prior comparison between designs and integer tables.

\section{Connected comparison}

For this part allow $M$ itself to be a design, and assume
\[
 \rho=\max(\|X\|_{\rm op},\|Y\|_{\rm op})=o(1),\qquad
 V=D^2+K/k^4 .
\]
Use the fixed-gap cutoff $N$ and the truncated coefficient norm in Part II, Sections 2--3. We will show
\[
 \left\|\log R_X-\log R_Y-\tfrac14D^2 z^4\right\|_*=o(V).
 \tag{4}
\]
For cycles the degree-two coefficients agree. On the centered subspace the two spectra of $XX^T,YY^T$ to be compared have the same sum, with the latter constant $s$. The degree-four trace difference is $D^2$. For $\ell\ge3$ the trace difference in degree $2\ell$ has modulus at most $\binom{\ell}{2}\rho^{2\ell-4}D^2$ by Taylor's theorem, proving the required cycle bound. Also $\rho^2\le s+D\le 1/k+D$.

For connected noncycles the absolute weight on either table is bounded by $C^d b k^{-d}$, where $d$ is excess, by (9) in Part II and $S(M/k)=b/k$. For $d\ge4$, retaining the $d$ dependence in Section 5 there gives a total
\[
 O(b k^{-4}\ell_n^{12})+O(n^{-30})=o(K/k^4).
\]
Indeed the sum starts with $(C d)^d b k^{-d}\ell_n^{3d}$, use $d^d\le d^4 N^{d-4}$ for $d\ge4$, and $N\ell_n^3/k=o(1)$. The logarithm is harmless by the polynomial margin in $b=o(K)$.

For $1\le d\le3$ and degree $j>30$, a direct bound using at most $2d$ high labels and $3d$ paths is
\[
 C^d b^{2d} k^{-d}\rho^{j-6d}.
\]
Indeed each path of length $t$ gives at most $k^{-1}\rho^{(t-2)_+}$. The number with weights at fixed $d,j$ is $O_d(j^{3d})$ by Section 3 of the estimates. Their total tail is thus $O_d(b^{2d}k^{-d}\rho^{31-6d})$. For $D\ge1/k$ use $\rho^4\le4D^2$ and $b^2/k=o(1)$. For $D<1/k$ use $\rho^2\le2/k$. In either case this is $o(V)$.

\section{The remaining fixed graphs}

Proceed by induction on the edge count in fixed connected graphs of minimum degree at least two. Cycle differences are $O(V)$, and we prove $o(V)$ for noncycles. Each individual connected weight is $O(b)$ by the cycle bound or the preceding absolute noncycle bound. A leaf forces zero. An isolated vertex contributes $n$ and is stripped explicitly. Graphs with excess at least four have already been treated.

\textbf{Parallel edges.} For a bundle of multiplicity $r\ge2$, the two possible entries $x$ of $X$ or $Y$ satisfy $x^r=a_r x+c_r$, with $a_r=O(k^{1-r})$, $c_r=O(k^{-r})$. Keeping a single edge gives a connected graph with factor $O(1/k)$. Deleting the bundle gives at most two components, with product difference $O(bV)$ if neither is isolated. At most one isolated vertex is possible apart from the pure bundle, whose weights agree. One isolated vertex costs $n$ and leaves a connected difference $O(V)$. These contributions are $o(V)$ since $n/k^2=b/k=o(1)$.

\textbf{One degree-two vertex, $d\ge2$.} In a simple graph sum over such a vertex, giving $sP+E$ or $sP+E'$. The $sP$ terms identify the neighbors or merely delete the two edges, with coefficients $s$ and $-s/n$. There are no isolated vertices, since the two neighbors are distinct and had degree at least two. The product difference is at most $O(bV)$, so the coefficients suffice. For the error term use
\[
 \sum_{ab}|E_{ab}|\le k^2 D^2
 \tag{5}
\]
by integrality of $k^2 E$, and similarly for $E'$. Keep both neighbors as roots. Each remaining component contains a root, and choosing a forest towards the roots leaves exactly $d+1$ edges outside it. Sum tree branches using the absolute line sums at most two, and use $1/k$ on the other edges. This gives $O(k^{1-d}D^2)=o(V)$.

\textbf{Two degree-two vertices, $d=1$.} A simple bipartite graph of this type has at least five vertices and at most two with higher degree, so take two degree-two vertices on the same side. Eliminate them simultaneously. There are now two Gram entries, and their neighbor pairs involve $r=2,3$ or $4$ distinct vertices.

For the two $sP$ factors the only identifications are of the neighbor pairs. At most three components remain before identifications, since two degree-two vertices have been removed. There are at most two isolated vertices, as any such vertex had both deleted vertices as its only neighbors. If both pairs are identified, two potential isolated vertices have been merged, so at most one remains. Thus after stripping isolated vertices the coefficients are at most $O(n/k^2)$ in all cases, from $s^2$, $s^2/n$ or $s^2/n^2$ and the indicated isolate factors. The remaining product differences are $O(b^2 V)$ by induction. Including the coefficients and isolates, the largest cost relative to $V$ is $O(b^2n/k^2)=O(b^3/k)=o(1)$ by (3). If no edges remain the corresponding difference is zero.

For any term containing an error entry, keep the $r$ neighbor vertices as roots. A forest on the remaining graph with one root per component of the forest leaves $r-1$ edges outside it. Bound them by $1/k$ each, with all tree sums bounded by constants. For two errors the sum over the roots of their absolute product is $\le n^{r-2}D^2$ by Cauchy--Schwarz, allowing coincident pairs. This costs $O(b^{r-2}D^2/k)=o(V)$. For one error and one $sP$ the root sum is bounded by
\[
 C k^2 D^2 s\, n^{r-3}.
\]
Indeed use (5) and the absolute line sums of $P$ for $r=3,4$. For $r=2$ the diagonal of $E$ vanishes and only the off-diagonal $1/n$ of $|P|$ contributes. The bound after the forest factor is $O(D^2 b^{r-3}/k)=o(V)$.

\textbf{Minimum degree three.} For a simple bipartite graph with $d\le3$ the only possibility is $K_{3,3}$. Set $T_{abc}=\sum_i X_{ia}X_{ib}X_{ic}$. We have $\max|T_{abc}|\le k^{-2}$ by endpoint norms. Consequently
\[
 |W_X(K_{3,3})|
 \le k^{-2}\sum_{abc}T_{abc}^2
 =k^{-2}\sum_{ij}(XX^T)_{ij}^3
 \le k^{-3}\big(D^2+(n-1)s^2\big).
\]
The last summand is $O(b/k^4)=o(K/k^4)$. The same estimate applies to $Y$ with $D=0$. This closes the induction and proves (4).

\section{Transfer to the permanent and the uniform gap}

When $D^2=o(1)$, exponentiating (4) in the truncated algebra gives
\[
 R_X-R_Y=R_Y\big(\tfrac14D^2z^4+o_*(V)\big).
\]
The norm of $R_Y$ may grow. By (11) of Part II and its proof it is $O(F(J+Y))$. The absolute tails above $N-4$ of both weighted polynomials are $O(n^{-30})$, and the factorial weights below $N$ are $1+O(N^2/n)$. More explicitly, for $T_N(f)=\sum_{j\le N} a_j^{-1}[z^j]f$ the operator norm in the coefficient norm is at most $1+O(N^2/n)$. For $j\le N-4$ we have $a_{j+4}^{-1}/a_j^{-1}=1+O(N/n)$. Consequently
$
 T_N(z^4 R_Y)=F(J+Y)+O(N/n)\|R_Y\|_*+O(n^{-30}).
$
The shift error is multiplied by $D^2/4$, while the remainder has weighted sum at most $(1+O(N^2/n))\|R_Y\|_*o(V)$. Thus after division by $F(J+Y)$ both errors are $o(V)$. The tails are $o(V)$ even before division, and $F(J+Y)\ge1$ by van der Waerden. Taking the log gives the claimed error $o(V)$ in the log ratio.

For $D^2$ bounded below along a subsequence, one must avoid linearizing the exponential. Apply (2) of Part II directly to both tables. Their log ratio equals the difference of the two cycle series at one plus $o(1)$, which is $(1/4+o(1))D^2$ by the spectral calculation. Together these subsequence arguments give (2) for every sequence as stated by (1), and a spread $o(K/k^4)$ among designs.

Finally suppose the uniform lower bound failed along some sequence by a fixed factor below one. The design upper bound of Part I, Section 2 implies the offending binary tables are near minimizers by (1) there. Thus they have $\rho=o(1)$ by the binary stability result, whose proof is independent of the design comparison. Now (1) and (2) contradict the failure. A switch on two rows of a design exchanging a one and a zero in each exists since $k>\lambda$. The two selected columns differ on $2K$ rows, of which two are selected. Each remaining differing row changes each of its two intersections with the selected rows by one in modulus, and the selected pair keeps its intersection. Thus $Q=8(K-1)$ including both orientations. For the nontrivial parameter range $K\to\infty$ this gives a nondesign with $\rho=o(1)$ by a perturbation of norm $O(1/k)$, proving the upper comparison. $\square$

The large-order qualification matters. For instance the Fano design at $(7,3,1)$ has 84 one-switch neighbors, all with the same permanent 24 as the design, as recorded in [L]. For its complement the 84 neighbors likewise retain permanent 144. Both have $K=2$ and give $Q=8$ after a switch. See the computational checks below.

The constant in the minimum possible nonzero defect is left open between four and eight on the scale $K$. The proof uses neither classification of designs nor equality of their permanents.

\division{Part V}{Stability for integer matrices}{V \enspace / \enspace INTEGER STABILITY}
We extend the binary stability criterion of Part I to integer tables, at the same exponent, using the adaptive estimate from Part III.

\textbf{Theorem.} Fix $0<\epsilon<1/4$, and take $n^{3/4+\epsilon}\le k\le n$. Let $M$ be any nonnegative integer table of order $n$ and line sums $k$. With $B=M/k$, $b=n/k$, $J=\mathbf1\mathbf1^T/n$ and $X=B-J$, put
\[
 e(B)=\frac{\sum_{ij}M_{ij}(M_{ij}-1)}{k^2}
 =\|B\|_F^2-b,\qquad R(X)=\operatorname{tr}((XX^T)^2).
\]
Then
\[
 \frac{\operatorname{per}(B)}{m(n,k)}\longrightarrow1
 \quad\Longleftrightarrow\quad
 e(B)=o(1)\quad\text{and}\quad R(X)=o(1).
 \tag{1}
\]
By the exact minimizer theorem the denominator can equally be the integer minimum. The two quantities on the right are nonnegative and computable from the table, without evaluating a permanent. The fourth moment is important when $b$ grows, since the elementary estimate $R(X)\le\|X\|_{\rm op}^2\|X\|_F^2$ then has a growing factor.

The difficulty is that $o(1)$ excess in the log permanent need not satisfy the stronger error bound (4) of Part I. The number of averaged lines may be much larger than in its exact-minimizer proof. We give an argument in a ball of fixed Frobenius radius which detects any nonvanishing distance to the averaged table.

\section{A local logarithmic quadratic approximation}

Use $l=\log(en)$, $P=I-J$, $F(A)=\operatorname{per}(A)/(n!/n^n)$. Suppose $U$ is doubly stochastic, $Y=U-J$, and
\[
 \|U\|_F^2=b+o(1),\qquad
 R(Y)=o(1),\qquad
 \max_{\rm lines}\|\text{line of }U\|^2=O(l/k).
 \tag{2}
\]
Then $\rho=\|Y\|_{\rm op}=o(1)$ and $\eta=\|U\|_{\max}=O(\sqrt{l/k})$. In particular the fixed-gap estimate in Part II, with its fixed cutoff as recorded in Part III, Section 4, gives
\[
 \log F(U)=(b-1)/2+o(1).
 \tag{3}
\]

We claim there is a fixed $r_*>0$ such that for every real centered $V$ with $\|V\|_F\le r_*$ we have
\[
 \log\frac{F(U+V)}{F(U)}
 =\langle Y,V\rangle+\frac12\|V\|_F^2
 +O(\|V\|_F^3)+o(1)\|V\|_F,
 \tag{4}
\]
\[
 \|P(\nabla\log F)(U+V)P-Y\|_F=O(\|V\|_F)+o(1).
 \tag{5}
\]
Both are uniform over directions. The constants and $r_*$ do not depend on order.

\subsection*{Control of higher derivatives}

For complex centered $V$ in a fixed small ball consider the holomorphic function
\[
 f(V)=F(U+V)\,F(U)^{-1}\exp\left(-\sum_{ij}Y_{ij}V_{ij}\right).
\]
We have $|f(V)|=O(1)$ throughout the ball, even though $\|Y\|_F$ can diverge. Here are details of the complex estimate used for this assertion.

Write $H=Y+V$ and take $\|V\|_F\le r$ for a sufficiently small constant $r$. Use singular value decomposition and Wick pairing for the full permanent, with one common constant mode for $J$. Cauchy--Schwarz gives
\[
 |F(J+H)|\le
 \big(F(J+(HH^*)^{1/2}) F(J+(H^*H)^{1/2})\big)^{1/2}.
\]
\textbf{Lemma S1 (complex covariance).} Suppose $V^{\rm cov}$ is Hermitian positive semidefinite with operator norm at most a sufficiently small absolute constant, $G$ is a proper centered complex Gaussian of that covariance, and $V^{\rm cov}h=0$. For $v_i=V^{\rm cov}_{ii}$ and $w_i=((V^{\rm cov})^2)_{ii}$ the bound (2) of Part III holds for $\log\mathbb E\prod_i|h_i+G_i|^2$ with the same form of absolute constants, uniformly in dimension and in $h$.

\emph{Proof.} In real pairs each block of $K$ now represents multiplication by the complex covariance entry divided by two. This is complex-linear, so the trace of the product with three antilinear blocks is still zero. The quadratic trace uses $\|K_{ij}\|_F^2=|V^{\rm cov}_{ij}|^2/2$, where $V^{\rm cov}$ denotes the covariance. The covariance inequalities in real pairs, marginal isotropy before the tilt, and the remaining norm estimates are unchanged. In particular, for the real representation $\mathcal R$ acting on pairs, $K=\mathcal R(V^{\rm cov})/2$. Hence $\operatorname{tr} K^j=2^{1-j}\operatorname{tr}((V^{\rm cov})^j)$ and the $i$th diagonal block of $K^2$ is $w_i I_2/4$. The condition on $h$ annihilates the linear term as before. The difference of the tilted and original real covariances is bounded on both sides by a constant multiple of $K^2$ using the factorization in Part III, \S{}1. Thus all fourth-order Taylor bounds use the same $v_i w_i$ error. This proves the assertion. $\square$

\textbf{Application to the centered ball.}

Only the constant mode must be integrated separately since $\|H\|_{\rm op}\le r+o(1)$. The fourth spectral moment of $H$ is bounded by the Schatten triangle inequality. For either covariance square root, the diagonal of its square consists of squared row or column norms $w_i$ of $H$. With $v_i$ denoting the covariance diagonal, $\sum_i v_iw_i\le\sum_i w_i^{3/2}=O(1)$. Indeed the latter is bounded by a constant times the sum of the cubes of line norms for $Y$ and $V$ separately, at most $O(\sqrt{l/k}\, b+\|V\|_F^3)$. The constant-mode integration in Part III, Section 1 gives
\[
 \log |F(J+H)|\le\tfrac12\|H\|_F^2+O(1)
\]
with the usual convention for zeros. Together with (3) this proves the uniform bound on $f$.

Since $f(0)=1$, the one-variable Cauchy estimates on lines show $|f(V)-1|\le1/2$ on a smaller ball. The analytic branch of $\log f$ through zero is uniformly bounded there. Its derivatives through order three have bounded multilinear norm on a further concentric ball. This follows by applying Cauchy's estimate along up to three unit directions on a polydisc of fixed radius. In particular for real $V$ in this ball $F(U+V)>0$. To prove (4) and (5) it remains to verify uniformly for real centered $\|H\|_F=1$ that
\[
 \partial_H\log F(U)=\langle Y,H\rangle+o(1),\qquad
 \partial_H^2\log F(U)=1+o(1).
 \tag{6}
\]

\subsection*{Two marked edges}

\textbf{Lemma S2 (one and two marked edges).} Under (2), let $H$ range over real matrices of Frobenius norm one and zero row and column sums. Take the fixed-gap cutoff $N=\lceil4(b+l)l^2\rceil$ and the absolute coefficient norm through $N$ of Part II. To avoid confusing the matrix $U$ and the noncycle series, denote the latter by $Z_*(Y,z)=\log R_Y(z)-C_Y(z)$. For the two derivative orders $a=1,2$ we claim
\[
 \|\partial_H^a Z_*(Y,z)\|_*=o(1).
 \tag{7}
\]
The same norms restricted to $N/3<j\le N$ are $O(n^{-20})$. For $R_Y$ itself and its first two directional derivatives the tails above $N/3$, with or without factorial weights, are $O(n^{-20})$. All claims hold uniformly for the indicated $H$.

\emph{Proof.} We give the bounds for arbitrary Hilbert--Schmidt directions, since entrywise estimates alone would lose powers of the order here.

After compression of degree-two vertices a marked path has the alternating product with one or two occurrences of $H$ or $H^T$ replacing $Y$ or $Y^T$. Its Frobenius norm is at most one. All unmarked kernels have absolute line sums at most two and maximum entry at most $\eta$. In a core of excess $d\ge1$, fix the one or two marked positions.

\par\noindent\textbullet\enspace If all marks lie in one path which is not a bridge, choose a spanning unicyclic subgraph containing the marked path in its cycle. Bound the $d$ omitted edges by $\eta^d$ and sum off the branches. A cycle involving at least two kernels has absolute weight $O(C^d\sqrt b)$ by the Frobenius bounds for one marked and one unmarked kernel, and the operator bound two for the other absolute kernels. For a loop the sum of absolute diagonal entries of the marked product satisfies the same bound. Split the product into two nonempty parts separating the two marks if there are two, and use Frobenius Cauchy--Schwarz.
\par\noindent\textbullet\enspace If this path is a bridge, deleting it leaves two connected components, each of minimum degree at least two in the core, with respective excesses $d_1,d_2\ge0$ and $d_1+d_2=d-1$. Keep the attachment as a root on each side. The absolute rooted sum on side $i$ has sup norm at most $C^d\eta^{d_i+1}$ by a rooted spanning tree and absolute sum at most $C^d b\eta^{d_i}$ by a unicyclic subgraph. Therefore its Euclidean norm is at most $C^d\sqrt{b\eta}\,\eta^{d_i}$. Pairing through the marked kernel of norm at most one costs at most $C^d b\eta^d$.
\par\noindent\textbullet\enspace If the marks are in distinct paths with respective kernels $K_1,K_2$, use $|K_1 K_2|\le(|K_1|^2+|K_2|^2)/2$ on the two entries at a given labeling. In the first term delete the second path and keep the ends of the first as roots. Their squared kernel has total sum at most one, also for coincident ends. If deletion leaves a connected graph, after removing the first path as well a rooted forest with one root per tree exists. With distinct roots it leaves $d$ edges outside, and with a single root it leaves $d-1$. In the latter case the marked kernel in the first path is a loop. It has at least one unmarked factor. Its \textbf{diagonal} has squared sum at most $\eta$, by splitting off a nonempty unmarked outer segment with all row or column squared norms at most $\eta$, and bounding the other factor in Frobenius norm by one. This supplies the missing factor. If the deleted second path is a bridge, its component without the first mark instead contributes at most $C^d b\eta^{d_2}$ by a spanning unicyclic subgraph. On the other component, of excess $d_1=d-1-d_2$, removal of only the first path leaves $d_1+1$ nontree edges for distinct roots and $d_1$ for a single root. Again the loop estimate supplies the missing factor. The second term is symmetric.

Thus each term is bounded by $C^d b\eta^d$. The counts of Part II, Section 3 apply also here. For $j>C_0 d l$ the direct path estimate with $\rho\le3/4$ leaves a negligible tail, since the two marked positions can interrupt at most two paths and lose at most six further powers of decay. Otherwise each core has at most $(Cdl)^2$ mark choices. Summing using $d^d\le d N^{d-1}$ and $\eta N l^3=o(1)$ gives $O(b\eta l^5)=o(1)$. This proves (7). For clarity about the high-degree portion, if $j>N/3$ and $j\le C_0 d l$, then $d>N/(3C_0l)$. After absorbing the two marks into a polynomial prefactor the geometric ratio is bounded by $C\eta N l^3=n^{-\Omega_\epsilon(1)}$. The starting index tends to infinity since $N\ge4l^3$. For $j>C_0dl$ take $C_0$ sufficiently large to absorb the label count and mark choices by the exponential decay of the unmarked path segments. These estimates give $O(n^{-20})$ for the claimed part of the formal logarithmic derivatives. For $R_Y$ use the fixed-gap argument for $Y+xH$ on $|x|\le1/32$ for large $n$. The operator norm remains bounded away from one and the Frobenius square is $O(b+l)$. The coefficient bound in Part II, \S{}2 is exponentially small beyond $N/3$ since its exponent is $O((b+l)l)-\Omega(N)$ there or smaller. Markov's inequality for a polynomial of degree at most $n$ on this fixed interval loses at most $O(n^4)$ after two derivatives. This proves the two tail assertions. $\square$

\subsection*{From logarithmic coefficients to (6)}

At $z=1$ the first cycle derivative differs from $\langle Y,H\rangle$ by $O(\rho\sqrt{R(Y)}/(1-\rho^2))$, by summing $\|(YY^T)^iY\|_F$ for $i\ge1$. The second cycle derivative is $1+O(\rho^2)$ by using two marked Frobenius factors and the operator norms on all remaining factors in each trace. The sums of absolute coefficients are respectively $O(\sqrt b)$ and $O(1)$.

For precision, first evaluate the derivative polynomials without factorial weights. The unweighted polynomial $R_Y(z)$ and its first two derivatives in direction $H$ have tails above $N$ of size $O(n^{-30})$ at one by the fixed-gap coefficient argument, using the polynomial derivative inequality twice. For the products with derivatives of $\log R_Y$ in the truncated algebra one may also discard degrees above $N/3$ in each factor, up to $O(n^{-20})$ in the logarithmic derivative factors and $O(n^{-20})$ in the tail of $R_Y$. Indeed the same cutoff proof works at $N/3$, and for the noncycle series use the preceding mark estimates with $j>C_0 d l$ or $d>N/(3C_0 l)$ in their geometric sum. The cycle tails decay geometrically. Thus the products in the first two formal derivatives of $R_Y=\exp(\log R_Y)$ may be evaluated at one with negligible relative error even in the second derivative. The unweighted value is comparable with $e^{L(Y)}$ by Part II, Section 6.

The truncated norms of $R_Y$ and its first two derivatives are $O(e^{L(Y)})$, $O(\sqrt b\,e^{L(Y)})$ and $O(b e^{L(Y)})$ by the formal derivative identities and (7). Restoring factorial weights changes the first log derivative by $O(\sqrt b\,N^2/n)$ and the second by $O(bN^2/n)$, both $o(1)$ since $bN^2/n=O(b(b+l)^2l^4/n)=o(1)$ for $b\le n^{1/4-\epsilon}$. Equivalently one can use $R''/R-(R'/R)^2$ with the indicated relative errors. The weighted derivative tails are negligible as well. This proves (6). Integrating the uniformly bounded third derivative of $\log f$ proves (4) and (5).

\section{Necessary conditions for integer near minimizers}

Suppose the left side of (1) holds. Then $\log F(B)=(b-1)/2+o(1)$. Use the first averaging of Part I, Sections 4--5 at $T=C_2 l/k$, including the adaptive step after (10) there. The resulting group average $U$ satisfies $R(U-J)=o(1)$. The fixed-gap argument of Part I, (11)--(12), with the upper error now $o(1)$, gives $E=o(1)$ and $a/k=o(1)$ since $E\ge aT/128$. Here $a$ counts the changed lines on both sides. Let $\Omega$ be the positive support of $B$ off the changed lines. We also have
\[
 \sum_\Omega (U_{ij}-1/k)^2+\sum_{\Omega^c}U_{ij}^2=o(1).
 \tag{8}
\]
In fact the same estimate for the adjusted weights $D$ follows from (11) there. To pass to $U$, the relative closeness can be taken $O(\sqrt T\,l)$ by the fixed-gap derivative estimate and the inversion of the row and column equations in Section 3 there. Hence $\|D-U\|_F=O(\sqrt{T(b+l)}\,l)=o(1)$. Also $\|D\|_F^2=b+o(1)$ implies $\|U\|_F^2=b+o(1)$ since $(b+l)\sqrt T\,l=o(1)$. Together these verify (2).

Assume along a subsequence that $\|B-U\|_F$ is bounded away from zero. Follow the finite group-averaging procedure from $B$ to $U$, interpolating the parameter of each pair operation continuously. Stop at a doubly stochastic $C$ with $\|C-U\|_F=t$, where $t>0$ is a sufficiently small fixed constant below that lower bound. The support of $C$ off the changed lines is unchanged. The entropy function of Part I satisfies $\log F(B)\ge\Phi(C)$.

\textbf{Order of limits.} The subsequence under consideration has a fixed positive lower bound on the putative distance. First fix $t$ below that bound and below the constants required by the local expansion. Next take $n$ large with this $t$ fixed, so that all $o(1)$ errors are smaller than any prescribed multiple of $t^2$. The constants in the $O(t^2)$ and $O(t^3)$ terms below are independent of this choice of small $t$. No lower bound on the rate of convergence of the original excess is required.

We show that $C$ is the marginal matrix of doubly stochastic Gibbs weights $D$ with
\[
 \|D-C\|_F=O(t^2),\qquad |D-C|\le O(t)C.
 \tag{9}
\]
In the Brouwer argument of Part I, Section 3 intersect the doubly stochastic set with
\[
 \|D-C\|_F\le t,\qquad |D-C|\le C/2.
\]
Throughout, $\|D-U\|_F\le2t$ and $\|D-J\|_{\rm op}\le2t+o(1)$. Write $Z=P(\nabla\log F)(D)P=Y+H$ with $\|H\|_F=O(t)+o(1)$ by (5). For the row right-hand side $a_i=\sum_j D_{ij}Z_{ij}$ of the cofactor equations, the $H$ term has Euclidean norm at most $(2t+O(\sqrt T))\|H\|_F$ by rowwise Cauchy--Schwarz. The $Y$ term has squared Euclidean norm at most
\[
 \sum D_{ij}Y_{ij}^2
 \le \|U\|_{\max}\|Y\|_F^2+
 \|D-U\|_F\|Y\|_{\max}\|Y\|_F=o(1)
\]
by Jensen and (2). The column estimate is identical. Thus the row and column corrections $u,v$ and the constant correction $c$ to the cofactor ratios satisfy
\[
 \|u\|+\|v\|+\sqrt n\,|c|=O(t^2)+o(1)
\]
by inversion on centered Euclidean space. Consequently $\|W(D)-\mathbf1\mathbf1^T\|_{\max}=O(t)+o(1)$ and
\[
 \|\mathcal M(D)-D\|_F=O(t^2)+o(1).
\]
For the second bound multiply the cofactor error entrywise by $D$. The $Y$ part costs $\|Y\|_{\max}\|D\|_F=o(1)$, the $H$ part costs $\|D\|_{\max}\|H\|_F=O(t^2)+o(1)$, and the line corrections use the squared line norms of $D$ bounded by one. Thus $D\mapsto C+D-\mathcal M(D)$ maps the displayed set into itself for small fixed $t$ and large $n$. Brouwer proves (9), with constants uniform for small $t$.

For this $D$ put $V=D-U$. By (8) and $\|V\|_F\le2t$,
\[
 \langle Y,V\rangle=\langle U,V\rangle
 =k^{-1}\sum_{\Omega} V_{ij}+o(1)\ge -a/k+o(1)=o(1)
\]
in the sense of a lower bound. Indeed the mass of either table on $\Omega$ is between $n-a$ and $n$, because outside the changed lines $D$ has the support of $C$. By (4), (9) and $\|V\|_F=t+O(t^2)$,
\[
 \log F(B)\ge\Phi(C)\ge\log F(D)
 \ge \frac{b-1}2+\frac{t^2}{2}-O(t^3)-o(1).
\]
Choosing $t$ sufficiently small gives a contradiction. Thus $\|B-U\|_F=o(1)$. The operation $B\mapsto U$ is an orthogonal projection for the Frobenius inner product, since it replaces each rectangle by its mean. Therefore $\|B\|_F^2=\|U\|_F^2+\|B-U\|_F^2=b+o(1)$. The Schatten triangle inequality gives $R(B-J)=o(1)$ as well.

\section{Sufficiency}

Assume $e(B)=o(1)$ and $R(B-J)=o(1)$. Use the same grouping at $T=C_2 l/k$. A line of squared norm $x$ has $x\ge1/k$ by integrality, and the excesses $x-1/k$ sum to $e(B)$ on either side. The total squared norm of lines exceeding $T$ on either side is at most $e(B)/(1-1/(kT))$. From the replication equations (7) of Part I, each active row has squared norm above $T$ and requires at most twice its squared norm divided by $T$ rows in its group. Likewise for columns. Hence $a=O(e(B)/T)$ and the original squared mass on the changed lines is at most $2e(B)+a/k=o(1)$. By orthogonal projection $\|B-U\|_F=o(1)$, $\|U\|_F^2=b+o(1)$ and $\langle U-J,B-U\rangle=0$. The fourth moment of $U-J$ tends to zero by contraction. Apply (3)--(4) to $V=B-U$ to obtain $\log F(B)=(b-1)/2+o(1)$. The asymptotic minimum in Part I and Part III proves (1). $\square$

\clearpage
\fancyhead[L]{\footnotesize\sffamily\color{mute}FINITE CHECKS AND REFERENCES}
\phantomsection\addcontentsline{toc}{part}{Finite checks and references}
{\Large\bfseries\color{ink}Finite checks and references\par}
\medskip
\lead{Reproduction.} Run the files separately in the \texttt{anc/} directory using standard Python 3.11 or later with assertions enabled. These finite checks do not certify the uniform asymptotic estimates.

\texttt{verify\_extension.py} checks short-path counts at excess one through three, connected coefficients up to degree six and the algebra of the Gaussian cancellation. It also checks selected marginal, averaging and design identities. \texttt{audit\_switch.py} checks the endpoint $k=n-1$ for $3\le n\le10$ and uses the Fano design as a control.

\texttt{independent.py} computes the permanent before and after all 5,922 single switches on eight cyclic designs and complementary designs, of orders 7, 11, 13 and 15. It uses a subset recurrence and the Ryser formula for representatives of the distinct values. A separate enumeration through order five takes row multiplicities into account.

\texttt{coefficients.py} compares a subset recurrence with an enumeration of edge multiplicities in connected bipartite multigraphs. It tests the formal logarithm through degree nine along one line of centered matrices of order eight, including the first two directional derivatives.

\bigskip
{\large\bfseries\color{ink}References\par}
\medskip
\refentry{[Ry]}{H. J. Ryser. \href{https://doi.org/10.1090/S0002-9904-1960-10494-6}{Matrices of zeros and ones}. Bull. Amer. Math. Soc. 66 (1960), 442--464.}
\refentry{[MM]}{M. Marcus and H. Minc. \href{https://doi.org/10.1080/00029890.1965.11970575}{Permanents}. Amer. Math. Monthly 72 (1965), 577--591.}
\refentry{[Mi]}{H. Minc. \href{https://doi.org/10.1080/03081088308817488}{Theory of permanents 1978--1981}. Linear and Multilinear Algebra 12 (1983), 227--263.}
\refentry{[W]}{I. M. Wanless. \href{https://doi.org/10.1080/03081080600562670}{On Minc's sixth conjecture}. Linear and Multilinear Algebra 55 (2007), 57--63.}
\refentry{[Mc]}{P. McCullagh. \href{https://arxiv.org/abs/1205.5723}{An asymptotic approximation for the permanent of a doubly stochastic matrix}. arXiv:1205.5723.}
\refentry{[D]}{Davis project. \href{https://itsdavis.com/solved-conjectures/results/real-van-der-waerden-radius/hilbert_schmidt_limit/}{Hilbert--Schmidt estimate for the real van der Waerden radius}. Online research notes. The coefficient identity used here is included in Part II.}
\refentry{[L]}{Y. Lavi. Minc's list, entries \href{https://yair-lavi.com/mincs-list/conjecture-5/index.html}{5}, \href{https://yair-lavi.com/mincs-list/conjecture-6/index.html}{6} and \href{https://yair-lavi.com/mincs-list/conjecture-24/}{24}. Online catalogue and finite comparisons.}
\refentry{[S]}{S. Sra. \href{https://hexagonmath.org/2611.00118v1}{A new proof of van der Waerden's inequality, and beyond}. Hexagon 2611.00118v1, Theorem 2.1 and Corollary 6.6.}
\refentry{[WZ]}{J. Wang and Q. Zhu. \href{https://hexagonmath.org/2611.01332v1}{The permanent of the complement of the projective plane of order three is minimal}. Hexagon 2611.01332v1.}
\refentry{[P]}{B. Pouly. \href{https://hexagonmath.org/2612.02156v1}{Singular values of a matrix, its permanent and the cost of sampling without replacement}. Hexagon 2612.02156v1, Theorems 1.2 and 2.1, Corollary 10.2.}
\refentry{[MaMi]}{S. Mani and P. Mittal. \href{https://hexagonmath.org/2612.02252v1}{The line-sum $n-1$ case of Minc's Conjecture 24}. Hexagon 2612.02252v1.}
\end{document}